\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\input{glyphtounicode.tex}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareUnicodeCharacter{2115}{$\mathbb{N}$}
\DeclareUnicodeCharacter{2124}{$\mathbb{Z}$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{2211}{$\sum$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2227}{$\wedge$}
\DeclareUnicodeCharacter{2228}{$\vee$}
\DeclareUnicodeCharacter{2203}{$\exists$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2260}{$\neq$}
\DeclareUnicodeCharacter{27E8}{$\langle$}
\DeclareUnicodeCharacter{27E9}{$\rangle$}
\DeclareUnicodeCharacter{2223}{$\mid$}
\DeclareUnicodeCharacter{00AC}{$\neg$}

\newcommand{\REPOSTATUS}{commit \texttt{f89f85f}}

\begin{document}
\title{Tours of Beluhov's projection graphs $\Pi(a,b,2\alpha b-d)$ for general $\alpha$}
\hypersetup{pdftitle={Tours of Beluhov's projection graphs for general alpha},
  pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID \texttt{0009-0006-8032-7848}\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 21 December 2026}
\maketitle

\begin{abstract}
Let $0<a<b$ be coprime integers, put $d=b-a>2$,
$A=\lfloor b/d\rfloor\ge2$ and $r=a\bmod d$, and write $n=2Ab-d$.
We count the tours, as undirected edge sets, of Beluhov's projection
graph $\Pi(a,b,n)$, whose vertices are $0,\ldots,n-1$ and whose edges
join vertices at distance $a$ or $b$. Writing $d-r=qr+t$ with
$0\le t<r$, we show that the number of tours is
$g_A(q+1)^t\,g_A(q)^{r-t}$, where $g_A$ is defined from a letter model
in Section~\ref{setup:intro}: $g_A(h)$ counts words of $h$ $S$ letters for which every adjacent pair is compatible after a $B$ is placed at each end. The proof follows the column and return structure of
$\Pi(a,b,n)$, shows that no ghost $2$-factor is a tour for $d>2$, forces every
$S$ letter to be one of the $\binom{2A-1}{A-1}$ strings with $A-1$
ones, determines the port pairings of every letter, and reduces the
tour count to a product over $r$ chains. The case $A=2$ and $2r>d$ gives one tour. The main theorem is formalized in Lean~4 as
\texttt{Leaper.tour\_count\_general} (41 modules, zero \texttt{sorry} or \texttt{native\_decide},
depending only on the standard axioms
\texttt{[propext, Classical.choice, Quot.sound]}); see Section~\ref{formalA:sec}.
\end{abstract}

\section{Introduction}\label{setup:intro}

All intervals in this note are integer intervals, so $[0,n)$ means
$\{0,\ldots,n-1\}$. Throughout, $a<b$ are coprime positive integers,
$d=b-a>2$, $A=\lfloor b/d\rfloor\ge2$, $r=a\bmod d$, and
$n=2Ab-d$. The projection graph $\Pi(a,b,n)$ of
Beluhov~\cite{beluhov} has vertex set $[0,n)$, two vertices being
adjacent when their difference in absolute value is $a$ or $b$.
A \emph{tour} is a Hamiltonian cycle counted as an undirected edge
set: neither a starting vertex nor an orientation is distinguished.
A \emph{$2$-factor} is a spanning subgraph of degree two at every
vertex.

Division with remainder gives $b=Ad+r$ and $a=b-d=(A-1)d+r$.
Coprimality gives $\gcd(r,d)=\gcd(a,b)=1$, hence $0<r<d$, and $2a-b=(A-2)d+r>0$, so $2a>b$. No further assumption is needed: the cases $r=1$, $q=0$ and
$t=0$ below are allowed. The equality $2r=d$ would give $r\mid d$,
hence $r=1$ and $d=2$; under the hypothesis $d>2$ we therefore have
$2r\ne d$. Write
\[
 d-r=qr+t,\qquad 0\le t<r .
\]

Beluhov~\cite[Section~10]{beluhov} asked when a particular
construction gives the only tour. We quote his Conjecture~3
(p.~28) as in~\cite{conj3note}: the symbol $\alpha$ is lost in the
text extraction of the arXiv version, so we restore it, and we
read the factor $\alpha$ in the order $2\alpha b-d$ from the
construction paragraph on the same page.
\begin{quote}
Conjecture 3. Suppose that $2a>b$. Let $d=b-a$ and
$\alpha=\lfloor b/d\rfloor$. Suppose, furthermore, that $\alpha$ is
even and that $a\bmod d=b\bmod d>d/2$. Then the projection graph
$(a,b,2\alpha b-d)$ admits a unique tour.
\end{quote}
Version~4 of~\cite{conj3note} proves this conjecture for every even value of the construction parameter $\alpha$ (which is $A=\lfloor b/d\rfloor$ in the notation used here). The present note uses $A$ throughout and counts all admissible residues $r$, not only the conjecture's even-$A$, $2r>d$ regime.

\subsection{The letter model and the main theorem}

Put $m=\lfloor A/2\rfloor$, $w=2m+1$ and $N=2A-1$. An \emph{$S$
letter} is a string $b=b_0\ldots b_{N-1}$ of length $N$ over
$\{0,1\}$, indexed from $0$, with exactly $A-1$ ones. Distinct
strings are counted separately, even when the pairings defined
below coincide. The ports are the integers $0,\ldots,2m$.

The left pairing $L(b)$ is the near-perfect matching on the ports
produced by the following recursion. Start with the empty pairing
and a single free point $f=0$. For $i=1,\ldots,m$, increase both
ends of every existing pair by $1$, add the pair
$\{f+1,\,2ic_i\}$, and update $f=2i(1-c_i)$, where $c_i=b_{2i-2}$
if $A=2m$ and $c_i=b_{2i-1}$ if $A=2m+1$. The pairing $L(b)$ is the
result after round $m$, with free point the final $f$. The right
pairing $R(b)$ is obtained from $L(b^{\mathrm{rev}})$, where
$b^{\mathrm{rev}}$ is the reversed string, by replacing every
endpoint $u$ by $2m-u$. The letter $B$ is the all-zero string of length $N$; it is not an $S$ letter. Its letter graph and through edge are defined from its pairings in the same way as for an $S$ letter once the graph construction of Section~\ref{pair:sec} is available. Its free pairing points are $2m$ for $L(B)$ and $0$ for $R(B)$, since every $c_i$ is $0$ and the free point after round $i$ is $2i$.

For letters $X,Y$ put $C(X,Y)=1$ if the multigraph union
$R(X)\cup L(Y)$ on the $w$ ports is connected, parallel edges
retained, and $C(X,Y)=0$ otherwise. If the two free points
coincide, that point is isolated in the union; if they differ,
exactly two points have degree one and all others have degree
two, so connectedness is then equivalent to a single alternating
Hamiltonian path. For $h\ge1$ define
\[
 g_A(h)=\sum_{X_1,\ldots,X_h\in S}
   C(B,X_1)C(X_1,X_2)\cdots C(X_h,B),
\]
the sum running over all $h$-tuples of $S$ letters. With
$u_X=C(B,X)$, $M_{XY}=C(X,Y)$ and $v_X=C(X,B)$, this is
$uM^{h-1}v$ (with $M^0=I$ when $h=1$). For $h=0$ we take $g_A(0)=C(B,B)=1$; see Lemma~\ref{glueA:cc} for the proof.
Table~\ref{setup:gtable} lists $g_A(0),\ldots,g_A(4)$ for
$A=2,3,4,5$.

\begin{table}[htbp]
\centering
\caption{$g_A(h)$ for $h=0,\ldots,4$ and $A=2,3,4,5$, computed from
the definition above. The same computation compared the formula
of Theorem~\ref{setup:main} against independent counts on $3042$
rows for $A=2$, $20$ rows for $A=3$, $44$ rows for $A=4$ and $44$
rows for $A=5$; every row matched. See Section~\ref{checksA:sec}.}
\label{setup:gtable}
\begin{tabular}{c|ccccc}
$A$&$g_A(0)$&$g_A(1)$&$g_A(2)$&$g_A(3)$&$g_A(4)$\\ \hline
$2$&$1$&$1$&$2$&$3$&$5$\\
$3$&$1$&$3$&$18$&$90$&$468$\\
$4$&$1$&$1$&$28$&$199$&$2017$\\
$5$&$1$&$5$&$325$&$9225$&$311225$
\end{tabular}
\end{table}

\begin{theorem}[Main theorem]\label{setup:main}
Let $0<a<b$ be coprime integers with $d=b-a>2$ and
$A=\lfloor b/d\rfloor\ge2$. Put $r=a\bmod d$, write $d-r=qr+t$
with $0\le t<r$, and put $n=2Ab-d$. Then the number of tours of
$\Pi(a,b,n)$, counted as undirected edge sets, is exactly
\[
 g_A(q+1)^t\,g_A(q)^{r-t}.
\]
\end{theorem}

In particular, if $2r>d$ then $q=0$ and $t=d-r$, so the count is
$g_A(1)^{d-r}$. For $A=2$ this is $1$: there is exactly one tour,
as Conjecture~3 predicts. For $A=3$ it is $3^{d-r}$, for $A=4$ it
is $1$ again, since $g_4(1)=1$, and for $A=5$ it is $5^{d-r}$.

The fixed cases $A=3,4,5$ were counted in~\cite{count345}, with
explicit recurrences for $g_3,g_4,g_5$ and Lean formalizations
(\texttt{tour\_count\_a3}, \texttt{tour\_count\_a4},
\texttt{tour\_count\_a5}); the case $A=2$ and $2r<d$ was counted
in~\cite{countnote}, where the count is a product of Fibonacci
numbers; Version~4 of~\cite{conj3note} proves uniqueness for even $A$ and $2r>d$. Theorem~\ref{setup:main} is the
same formula with $A$ general and $g_A$ defined by the letter
model above. The general theorem is proved on paper in
Sections~\ref{setup:cols} to~\ref{glueA:sec} and is formalized in Lean~4 as
\texttt{Leaper.tour\_count\_general} at \REPOSTATUS{} in
\url{https://github.com/wray-lee/oeis-conjectures-lean}; see Section~\ref{formalA:sec}.
Version~2 corrects several typographical slips and notation collisions in Sections~\ref{setup:cols}--\ref{pair:sec} and clarifies the $A=2$ range in Section~\ref{checksA:sec}; the main theorem, numerical checks, and Lean~4 formalization are unchanged.

The hypothesis $d>2$ is used in Section~\ref{setup:cols} to
show that no ghost $2$-factor is a tour. At $d=2$ such ghosts can be tours and
are counted by a separate recursion, described in
Remark~\ref{setup:d2}; the formula of Theorem~\ref{setup:main}
is not asserted there.

\section{Columns, returns and the cut}\label{setup:cols}

Fix $A\ge2$ and coprime $a<b$ with $d=b-a>2$,
$A=\lfloor b/d\rfloor$ and $r=a\bmod d$. Then
$a=(A-1)d+r$, $b=Ad+r$, $0<r<d$ and $\gcd(r,d)=1$.
Put $H=a+b=(2A-1)d+2r$. Since $n=2Ab-d$,
\begin{equation}\label{setup:Hn}
 n=AH+(A-1)d .
\end{equation}

\subsection{Columns and the step}\label{setup:subcols}

Every vertex $v\in[0,n)$ is written uniquely as $v=u+Hi$ with
$0\le u<H$; the pair $(u,i)$ is the \emph{column coordinate} of
$v$, $u$ is the \emph{column} and $i$ the \emph{level} (row).
By~\eqref{setup:Hn} the extra level $i=A$ occurs exactly when
$u+AH<n$, that is, when $u<(A-1)d$. The \emph{height} of column
$u$ is therefore
\begin{equation}\label{setup:height}
 w(u)=A+1\ \text{if }u<(A-1)d,\qquad w(u)=A\ \text{otherwise},
\end{equation}
$A+1$ being called \emph{wide} and $A$ \emph{narrow}.

Every graph edge joins vertices at distance $a$ or $b$; direct it
as $+a$ or $-b$. From column $u$ both moves reach the same next
column
\begin{equation}\label{setup:T}
 T(u)=(u+a)\bmod H=\begin{cases}u+a,&u<b,\\ u-b,&u\ge b,\end{cases}
\end{equation}
with carry $c(u)=[b\le u]$. In levels, the $+a$ move goes from
level $i$ of $u$ to level $i+c(u)$ of $T(u)$, and the $-b$ move
to level $i+c(u)-1$, discarding targets outside the height
range. Every undirected edge arises exactly once in this way,
since $-b=a-H$ and the two lengths are distinct. Since $H=2a+d$, $\gcd(a,H)=\gcd(a,d)=\gcd(r,d)=1$, so the map $T$ is a single cycle on the $H$ columns. For $0\le u<H$ the \emph{specification} of $u$ is
$\operatorname{spec}(u)=(w(u),w(T(u)),c(u))$.

\begin{lemma}[Levels along an edge]\label{setup:layer}
Let $0\le u<H$, $0\le i<w(u)$, $0\le j<w(T(u))$ and
$\operatorname{spec}(u)=(w,w',c)$. The $s$-edge starting at
$u+Hi$ ends at $T(u)+Hj$ if and only if $s<2$ and $i+c=j+s$.
\end{lemma}
Substituting the two moves in the definition of $T$ gives this
directly. We record the four specifications that occur on return walks. The two equal-height steps are $U=(A,A,0)$ and $V=(A,A,1)$:
\[
 D=(A+1,A,0),\quad E=(A,A+1,1),\quad
 U=(A,A,0),\quad V=(A,A,1).
\]

For a $2$-factor $E$ write $z_i$ for the number of selected
incoming edges at row $i$ of a column, $o_i$ for the number of
selected outgoing edges at row $i$, and $Q=\sum_i z_i$ for the
total. The degree equations are
\begin{equation}\label{setup:degree}
 z_i+o_i=2,\qquad Q'=2h-Q
\end{equation}
along a step whose source height is $h$, the second identity by
summing the first over the source column. A \emph{run} is a
choice of masks along a list of steps satisfying
\eqref{setup:degree} at every column; a mask bit $2i+s$ records
the selected $s$-edge from row $i$, admissible only when
$0\le i+c-s<w'$.

\subsection{The first return and segments}\label{setup:subreturn}

Let $0\le x<d$ and walk $u\mapsto T(u)$ from $x$. Write
$\beta=[x+r\ge d]$, so $\beta=0$ is called \emph{S} and
$\beta=1$ \emph{B}. Since $2a=H-d$, induction on the walk gives
$u_0=x$,
\[
 u_{2j}=H+x-jd\quad (1\le j\le A-1+\beta),\qquad
 u_{2j+1}=x+a-jd\quad (0\le j\le A-1+\beta).
\]
The positive even columns $u_{2j}$ ($1\le j\le A-1+\beta$) are at least $b+R$ in value, where
$R=x+r-\beta d$, the smallest being $b+R$ at $j=A-1+\beta$;
the odd columns are at most $x+a<b$, and the last odd column
$u_{2A-1+2\beta}$ equals $R$. Hence the walk reaches $[0,d)$
again for the first time after $L=2A-1+2\beta$ steps. An odd
column $u_{2j+1}=(A-1)d+(x+r-jd)$ is wide exactly when
$x+r-jd<0$, that is, when $j>\beta$. Reading off heights and
carries from these values gives the step word of the segment:

\begin{lemma}[First return]\label{setup:return}
Let $0\le x<d$, $\beta=[x+r\ge d]$ and $L=2A-1+2\beta$. Then
$d\le u_k$ for $0<k<L$ and $u_L=R(x):=(x+r)\bmod d<d$. The
specifications along $u_0,\ldots,u_{L-1}$ are
\[
 D\,U\,(VU)^{\beta}\,(ED)^{A-2}\,E .
\]
\end{lemma}

The return map $R(x)=(x+r)\bmod d$ is a single cycle on $[0,d)$,
since $\gcd(r,d)=1$, $x\mapsto x+r$ is a single cycle. The
\emph{segment of $x$} is the list of source columns
$u_0(x),\ldots,u_{L-1}(x)$. Over all $x<d$ the segments
concatenate, in $R$-orbit order, to the full $T$-walk, so every
column of $[0,H)$ occurs exactly once as a segment source.
The last $A-2$ steps of every segment word are the common suffix of $(ED)^{A-2}E$ (empty when $A=2$).

The \emph{cut} preceding $x$ is obtained by moving those last
$A-2$ steps of the predecessor segment to the front of the
segment of $x$: the shifted segment of $x$ consists of the last
$A-2$ source columns of the segment of $R^{-1}(x)$, followed by
the first $L(x)-(A-2)$ source columns of the segment of $x$,
still called the shifted segment of $x$. Its first column, the cut column $P_x$,
has height $w=2\lfloor A/2\rfloor+1$; this is the central column
of the band in Lemma~\ref{setup:peel} below. For $A=2$ the shift
has length $0$ and $P_x=x$.

\subsection{Total degrees and clean factors}\label{setup:totals}

Let $Z_x$ be the incoming vector at column $x$ of a $2$-factor
and $Q_x$ its sum. By~\eqref{setup:degree} the word of
Lemma~\ref{setup:return} sends $Q_x$ successively to
$2(A+1)-Q_x$, then to $Q_x-2$ after $DU$; the pair $VU$ leaves
the total unchanged; each pair $ED$ adds $2$; and the final $E$
gives $6-Q_x$. Hence
\[
 Q_x+Q_{R(x)}=6\qquad(0\le x<d).
\]
At the return column $x$, which is wide, the outgoing $D$ step
has exactly one admissible edge from row $0$ and from row $A$,
to levels $0$ and $A-1$ respectively, and the incoming final
$E$ step has exactly one admissible edge into rows $0$ and $A$.
In a $2$-factor both are forced, so $z_0=z_A=1$ and $2\le Q_x$. The successive totals are $2(A+1)-Q_x$, $Q_x-2$, unchanged, $+2$ per $ED$ pair, and finally $6-Q_x$.
The relation $Q_{R(x)}=6-Q_x$ then gives $Q_x\le4$. Thus
$Q_x=2$ means $Z_x=(1,0,\ldots,0,1)$, $Q_x=3$ means exactly one
further interior row has incoming degree $1$, and $Q_x=4$ means
the interior rows sum to $2$.

\begin{lemma}[Total-degree alternatives]\label{setup:totalslem}
In any $2$-factor, either $Q_x=3$ for every $x$, or the totals
alternate between $2$ and $4$ around the $R$-cycle. In the
alternating case $d$ is even, $r$ is odd, and $r=1$; moreover no
B segment starts with total $2$.
\end{lemma}
\begin{proof}
If some $Q_x=3$ then $Q_{R(x)}=3$, and $R$ being a single cycle
gives $Q\equiv3$. Otherwise every total lies in $\{2,4\}$ and
consecutive totals sum to $6$, so they alternate; consistency
around the cycle forces $d$ even, and $R$ flipping the parity of
the residue at each step forces $r$ odd. A B segment cannot
start with $Q_x=2$: then $Z_x=(1,0,\ldots,0,1)$, every $D$ edge
is forced (each target row receives two edges), the following
$U$ step selects nothing, and at the $V$ step the top row would
have to emit two edges although only one admissible edge leaves
it. Hence in the alternating case every B start has total $4$. Since $d$ is even and $r$ is odd, $R$ flips parity and hence the total-$4$ positions form one parity class. The consecutive B starts $d-r,\ldots,d-1$ therefore force $r=1$. Since $d-1$ is odd, all even positions have total $2$.
\end{proof}

Call a $2$-factor \emph{clean} if $Q_x=3$ for every $x<d$. By
Lemma~\ref{setup:totalslem} a factor is clean or alternating.

\subsection{Peeling and the all-one cut}\label{setup:peel}

Read the band cyclically: start at the target narrow column of
the last $U$ of a segment word, pass through the following
$(ED)$ pairs and the final $E$, and stop at the first column
$C[0]$ of the next segment word. The band has $2A-2$ columns,
numbered $j=0,\ldots,2A-3$, even narrow and odd wide. Between consecutive band columns a narrow row $i$ is joined to the wide rows $i$ and $i+1$, in both directions of reading (by the definitions of $D$ and $E$).

\begin{lemma}[Peeling]\label{setup:peellem}
In any $2$-factor, for every $k\ge0$: at a wide band column
$j$ with $2k+1\le j\le2A-3-2k$, wide row $k$ is joined to narrow
row $k$ on both sides; and at a narrow band column $j$ with
$2k+2\le j\le2A-4-2k$, narrow row $k$ is joined to wide row $k$
on both sides. The same holds with rows reflected, wide row
$A-k$ and narrow row $A-1-k$ in place of rows $k$.
\end{lemma}
\begin{proof}
For $k=0$ at a wide column, row $0$ has only one possible
neighbour on each side, namely narrow row $0$ through the $E$ edge on the left and through the $D$ edge on the right (this left/right correspondence depends on the cyclic reading direction fixed above); degree two forces both edges. Narrow row $k$ at column $j$ in the
stated range has its two wide-row-$k$ neighbours already forced
by the wide assertion at $j-1$ and $j+1$, which lie in
$[2k+1,\,2A-3-2k]$; its degree is therefore exhausted by those
two edges. Wide row $k+1$ at column $j$ in $[2k+3,\,2A-5-2k]$ (when nonempty) has both narrow-row-$k$ neighbours exhausted
in the same way, so it joins narrow row $k+1$ on both sides.
This completes the induction on $k$. Reflection $i\mapsto A-i$
on wide rows and $i\mapsto A-1-i$ on narrow rows preserves the
adjacency narrow $i$ to wide $i,i+1$, and gives the reflected
assertions.
\end{proof}

The cut column is the band column $j=A-1$; its height is $w$:
it is wide of height $A+1=2m+1$ when $A=2m$, and narrow of
height $A=2m+1$ when $A=2m+1$. At this column the peeling bounds
cover the bottom $m$ rows ($k=0,\ldots,m-1$) and, by reflection,
the top $m$ rows, each with incoming degree exactly $1$; the
remaining middle row $m$ (the middle row) is the only row not covered.

\begin{lemma}[The all-one cut]\label{setup:cut}
Let $E$ be a clean $2$-factor. Then every cut column carries
incoming degree $1$ at every row, and therefore outgoing degree
$1$ at every row. Consequently the shifted runs of $E$ go from
the all-one vector of length $w$ back to itself along every
shifted segment, and every family of such shifted runs glues,
at the same row numbers across each cut, to a clean $2$-factor.
\end{lemma}
\begin{proof}
Start the band at $j=0$, the narrow column after the initial
$DU$ of a segment. Its total is $Q_x-2=1$ since $E$ is clean (by Section~\ref{setup:totals}).
Along the band the totals follow $Q'=2h-Q$ with $h=A$ at even
(narrow) columns and $h=A+1$ at odd (wide) columns, giving
total $1+2k$ at $j=2k$ and $2A-1-2k$ at $j=2k+1$ for $0\le2k\le2A-3$. At $j=A-1$
the total is $w$ in both parities of $A$. Peeling forces
incoming degree $1$ in the $2m$ rows other than the middle row;
the total being $w=2m+1$ forces the middle row to have incoming
degree $1$ as well. Outgoing degree is then $2-1=1$ at every
row. The shifted sources still partition the columns, since
shifting moves break points of the same cyclic walk; internal
degree equations hold inside each shifted run, and at each cut
one incoming and one outgoing selected edge meet, so permuting
rows is neither needed nor possible: gluing at equal row
numbers gives degree two throughout, and the reading of a
factor is unique because a mask bit records membership of its
edge.
\end{proof}

The S-segment shifted fillings are classified in Section~\ref{boxes:sec}; it remains to treat B.

\begin{lemma}[The shifted $B$ filling]\label{setup:Bletter}
Between two consecutive cuts with all-one incoming vectors,
the filling of a B segment is unique. In its central
$U\,V\,U$ steps each $U$ step selects exactly one edge, the
first $U$ selects the top-to-top edge, the second $U$ selects
the bottom-to-bottom edge, and $V$ is fully selected. The two
arms from the centre to the cuts are then forced step by step.
\end{lemma}
\begin{proof}
All-one at the left cut has total $w$; following the totals along the shifted word by~\eqref{setup:degree}, which is reversible since the total map $h\mapsto2h-\cdot$ is an involution, gives return total $Q_x=3$ for the underlying
segment, and at the centre the first $U$ step has source total
$2A-1$, hence selects exactly one edge in total, while the $V$
step has source total $1$. The top row at the $V$ source has
only one admissible outgoing $V$ edge, so its incoming edge is
forced; it must be the single selected edge of the first $U$,
namely top-to-top. Symmetrically the bottom row at the $V$
target forces the single selected edge of the second $U$ to be
bottom-to-bottom. The $V$ source total being $1$ then forces
every admissible $V$ edge to be selected, $2A-1$ edges in all.

From the second $U$ target to the right, and from the first
$U$ source to the left with incoming and outgoing exchanged
and rows reflected ($z\mapsto2-z$ for source totals, wide
$i\mapsto A-i$, narrow $i\mapsto A-1-i$), both arms start with a
single incoming edge at the bottom row and alternate $E,D$
steps to the cut; the left arm is the same band counted from
the other end. At distance $j=2k$ along an arm the narrow
incoming state is $1^{k+1}0^{A-2k-1}1^k$, and at $j=2k+1$ the
wide incoming state is $1^{k+2}2^{A-2k-2}1^{k+1}$; at
$j=A-1$ both are all-one. The states are forced inductively:
at an even step not yet at the cut, $k$ rows on each side are
already fixed and the next wide column has $k+1$ rows fixed on
each side, so narrow row $k$ must join wide row $k$, and the
remaining rows are forced onto the remaining wide rows; at an
odd step, $k+1$ rows on each side are fixed, only wide row
$k+1$ still owes an edge, and narrow row $k$ is already
saturated by the peeling edge, so it joins narrow row $k+1$.
Under $i\mapsto A-i$ (wide) the top row maps to the bottom row, so the reflected left arm also starts with a single bottom incoming edge. We assume a filling exists and identify it; uniqueness follows from forcedness at each step. Existence is supplied by gluing in Lemma~\ref{setup:cut} once admissibility is checked inductively: the displayed state at each step is legal by the induction hypothesis, and the forced edge is the unique legal edge not already used.
\end{proof}

\subsection{Exclusion of ghosts}\label{setup:ghost}

A tour is a connected $2$-factor. A $2$-factor that is not
clean is called a \emph{ghost} in this section.

\begin{lemma}[No ghosts for $d>2$]\label{setup:noghost}
Let $d>2$ and let $E$ be a tour of $\Pi(a,b,n)$. Then $E$ is
clean: every return total is $3$, and every cut column carries
incoming degree $1$ and outgoing degree $1$ at each of its
$w$ rows.
\end{lemma}
\begin{proof}
By Lemma~\ref{setup:totalslem}, if $E$ is not clean then the totals alternate between $2$ and $4$, $r=1$, and $d$ is even. Assume $d\ge4$ even and $r=1$, hence $R(x)=x+1\bmod d$. At total $2$
the state is $(1,0,\ldots,0,1)$, the first $D$ step is fully
selected, every target row receives two edges, and the second
step of the segment selects no edge. Colour a segment position
$(x,k,i)$, $0\le k\le L(x)$ including the terminal column, by
$1$ if $x=0$ and $k\ge2$, or $x=1$, or $x=2$ and $k<2$, and by
$0$ otherwise. Every segment has length at least $3$, so the
terminal colour is $1$ exactly for $x=0,1$ and the initial
colour is $1$ exactly for $x=1,2$; under $R(x)=x+1\bmod d$ these
agree at every junction. Inside a segment the colour changes
only across step $k=1$ of segments $x=0$ and $x=2$, and those
steps select no edge, so the colouring is constant on selected
edges. But positions $(0,0,0)$ and $(0,2,0)$ receive different colours ($d>2$ ensures $(0,0)\ne(0,2)$ as columns; for $d=2$ they coincide after identification), so $E$ is disconnected, contradicting that $E$ is a
tour. Hence every tour with $d>2$ is clean, and
Lemma~\ref{setup:cut} gives the cut conclusion.
\end{proof}

\begin{remark}\label{setup:d2}
The case $d=2$ is different. Then $r=1$, the two segments form
an $SB$ pair, the alternating case of
Lemma~\ref{setup:totalslem} is realised by ghosts whose second
step is empty, and after gluing, the two endpoint paths of the
$SB$ filling close into a single cycle together with whatever
inner cycles the filling contains. For even $d$ and $r=1$, let $N(C)$ count all runs on the unshifted word $C$ from $X=(1,0,\ldots,0,1)$ to $X$, without filtering cycles. At each step choose $2-z_i$ distinct legal targets per row and recurse on target indegrees, returning the final indicator of $X$. Each run specifies exactly one filling. Since every even return has state $X$, the independent double segments give $N(SS)^{d/2-1}N(SB)$ ghost $2$-factors. For $d=2$ split the ends of $SB$. Only the two extreme rows at each end have degree one; interior rows have degree two at the start and zero at the finish. The empty second step separates the ends, so each end has its own path joining its extremes. Identifying the ends joins these paths into one cycle. Thus only for counting ghost tours at $d=2$ do we restrict $N(SB)$ to runs without internal cycles. Positivity is not assumed.
Theorem~\ref{setup:main} is stated only for $d>2$, where
Lemma~\ref{setup:noghost} shows that no ghost $2$-factor is a tour for $d>2$.
\end{remark}

\section{Box closure and the intersection lemma}\label{boxes:sec}

Fix $A\ge 2$ and put $N_0=2A-1$ (not to confuse with $n_k$ below; the tile length is $N=N_0$). We recall the notation of Section~\ref{setup:intro} for the $S$ tile. The column heights are
\begin{equation}\label{boxes:L}
 L_k=\begin{cases} A+1,& k<A\text{ and }k\equiv A\pmod 2,\text{ or }
 k>A\text{ and }k\not\equiv A\pmod 2,\\ A,&\text{otherwise,}\end{cases}
 \qquad 0\le k\le N,
\end{equation}
$t_k=[L_{k+1}=L_k+1]$ (the height increment, not the carry in Section~\ref{setup:subcols}), and $w=L_0=L_N=2\lfloor A/2\rfloor+1$. A state at
column $k$ is $s\in\{0,1,2\}^{L_k}$; a mask at step $k$ chooses, for each row
$i$, $2-s_i$ distinct targets in $\{i+t_k-1,i+t_k\}\cap[0,L_{k+1})$, and the
target state $\tau$ is the indegree vector. The degree equations are denoted
(D). A \emph{filling} is a sequence of masks satisfying (D) from
$\sigma^0=(1)^w$ to $\sigma^N=(1)^w$. Write $\mathrm{Reach}_k$ for the states
reachable from $(1)^w$ and $\mathrm{Comp}_k$ for the states from which
$(1)^w$ at column $N$ is reachable, and $K_k=\mathrm{Reach}_k\cap
\mathrm{Comp}_k$. Prefix sums are $P_j(s)=\sum_{i<j}s_i$.

For $0\le k\le N$ put
\[
 n_k=\min(k+1,A,2A-k),\quad j_{\max,k}=\min(k,A-1),\quad
 v_k=\begin{cases}2,&k+A\text{ odd},\\0,&k+A\text{ even},\end{cases}
\]
\[
 \mathrm{lo}^*_k=(L_k-n_k)/2,\qquad \mathrm{hi}^*_k=\mathrm{lo}^*_k+n_k,
 \qquad Q_k=(L_k-n_k)+(n_k-1)v_k+1 .
\]
For $S\in\mathbb Z$ with $0\le j_{\max,k}-S<n_k$, $\sigma(k,S)$ is the state
with value $v_k$ on $[\mathrm{lo}^*_k,\mathrm{hi}^*_k)$, value $1$ outside,
and the anomaly position $a_k(S)=\mathrm{lo}^*_k+j_{\max,k}-S$ set to $1$.
The steps fall into six regimes, with primed quantities at column $k+1$:
{\setlength{\arraycolsep}{2.5pt}\[
\begin{array}{llll}
\text{R1a } k<A-1,\ k+A\text{ even}:&(A+1,A,0),&v_k=0,&\mathrm{lo}'=\mathrm{lo}-1,\ \mathrm{hi}'=\mathrm{hi},\ a'=a-b,\\
\text{R1b } k<A-1,\ k+A\text{ odd}:&(A,A+1,1),&v_k=2,&\mathrm{lo}'=\mathrm{lo},\ \mathrm{hi}'=\mathrm{hi}+1,\ a'=a+1-b,\\
\text{R2 } k=A-1:&(A,A,0),&v_k=2,&\mathrm{lo}=0,\ \mathrm{hi}=A,\ \mathrm{lo}'=0,\ \mathrm{hi}'=A,\ a'=a-b,\\
\text{R3 } k=A:&(A,A+1,1),&v_k=0,&\mathrm{lo}=0,\ \mathrm{hi}=A,\ \mathrm{lo}'=1,\ \mathrm{hi}'=A,\ a'=a+1-b,\\
\text{R4a } k>A,\ k+A\text{ odd}:&(A+1,A,0),&v_k=2,&\mathrm{lo}'=\mathrm{lo},\ \mathrm{hi}'=\mathrm{hi}-1,\ a'=a-b,\\
\text{R4b } k>A,\ k+A\text{ even}:&(A,A+1,1),&v_k=0,&\mathrm{lo}'=\mathrm{lo}+1,\ \mathrm{hi}'=\mathrm{hi},\ a'=a+1-b,
\end{array}
\]
}
where $b\in\{0,1\}$ is the increment of the parameter $S$; these are read off directly from the definitions of $L_k,n_k,v_k$ above.

\subsection{The decoder}

\begin{lemma}[Rule masks]\label{boxes:rule}
Let $\sigma(k,S)$ and $\sigma(k+1,S+b)$ be defined, $b\in\{0,1\}$, with
$(w,v,t)=(L_k,L_{k+1},t_k)$, $\mathrm{lo}=\mathrm{lo}^*_k$,
$\mathrm{hi}=\mathrm{hi}^*_k$, $a=\mathrm{lo}+j_{\max,k}-S$. Define the mask
$M(k,S,b)$ row by row: rows with $\sigma_i=2$ take no edge; rows with
$\sigma_i=0$ take both edges $(i,i+t-1)$ and $(i,i+t)$; the anomaly row $a$
takes $(a,a+t)$ if $b\ne (k+A)\bmod 2$ and $(a,a+t-1)$ otherwise; rows with
$\sigma_i=1$, $i<\mathrm{lo}$, take the upper edge if $t=0$ and the lower
edge if $t=1$; rows with $\sigma_i=1$, $i\ge\mathrm{hi}$, take the upper edge
if $t=1$ and the lower edge if $t=0$. Then $M(k,S,b)$ is legal, every row
has outdegree $2-\sigma_i$, its indegree vector is $\sigma(k+1,S+b)$, and
the number $p_k$ of $+a$ edges (edges $(i,i+t)$) satisfies
$p_k=\ell_k+b\oplus((k+A)\bmod 2)$, where $\oplus$ denotes addition modulo $2$ and
$\ell_k=(n_k-1)[v_k=0]+\mathrm{lo}^*_k[t_k=0]+(L_k-\mathrm{hi}^*_k)[t_k=1]$.
In the coding formula define $\mathrm{lo}_k:=\ell_k$; this is distinct from the block boundary $\mathrm{lo}^*_k$.
\end{lemma}

\begin{proof}
Write $l=\mathrm{lo}$ and $h=\mathrm{hi}$ for the block
$[l,h)$ at column $k$, and $l',h',a'$ for the block and anomaly at column
$k+1$. The parameters $(w,v,t)$ and the relations among $l,h,l',h'$ are
those of the table above. We compare, target by target, the indegree
produced by the displayed rule with $\tau_j=\sigma(k+1,S+b)_j$, which is
$v_{k+1}$ on $[l',h')$ except at $a'$, where it is $1$, and $1$ outside
$[l',h')$.

R1a ($t=0$, $w=A+1$, $v=A$; $v_k=0$, $v_{k+1}=2$; $l'=l-1$, $h'=h$;
$a'=a-b$). Rows $i\ne a$ in the block take both edges $i-1,i$; the anomaly
$a$ takes the single edge $a-1+b$; rows $i<l$ take the upper edge $i$;
rows $i\ge h$ take the lower edge $i-1$. A target $j\in[0,A)$ receives
from row $j$, from row $j+1$, and from row $a$ when $j=a-1+b$. For
$j<l-1$ only row $j$ contributes, giving $1=\tau_j$ since $j<l'$. For
$j=l-1$: row $j$ contributes $1$; row $l$ contributes $1$ if $l\ne a$; row
$a$ contributes $1$ if $a=l$ and $b=0$. Hence the indegree is $2$ if
$a=l$, $b=0$ (then $a'=l\ne j$ and $\tau_j=2$), $1$ if $a=l$, $b=1$ (then
$a'=j$ and $\tau_j=1$), and $2$ if $a>l$ (then $a'\ge l>j$ and $\tau_j=2$).
For $\mathrm{lo}\le j<h-1$ with $j=a$: row $j$ gives nothing, row $j+1$
gives $1$, and row $a$ gives $1$ iff $b=1$, for indegree $1+[b=1]$,
matching $\tau_j$ because $a'=a-b$ is $j$ iff $b=0$. For $j=a-1$: row $j$
gives $1$, row $j+1=a$ gives nothing, and row $a$ gives $1$ iff $b=0$, for
indegree $1+[b=0]$, matching $\tau_j$ since $a'=a-b$ is $j$ iff $b=1$. For
$j\notin\{a,a-1\}$ in the block, rows $j$ and $j+1$ each give $1$ and row
$a$ misses $j$, for indegree $2=\tau_j$ because $a'=a-b=j$ would force
$a\in\{j,j+1\}$. For $j=h-1$: row $h$ contributes $1$ through its lower
edge; row $j$ contributes $1$ iff $j\ne a$; row $a$ contributes $1$ iff
$a=h-1$ and $b=1$. Hence if $a=h-1$ the indegree is $1$ when $b=0$ (then
$a'=j$ and $\tau_j=1$) and $2$ when $b=1$ (then $a'=h-2\ne j$ and
$\tau_j=2$), while if $a<h-1$ the indegree is $2$ and $a'\le h-2<j$, so
$\tau_j=2$. For $j\ge h$ only row $j+1$ contributes, giving $1=\tau_j$
since $j\ge h'$. Every edge is legal: $l\ge1$ and $h\le A$ in this regime,
block rows have both targets in $[0,A)$, and $a-1+b\in[l-1,h-1]\subset[0,A)$.

R1b ($t=1$, $w=A$, $v=A+1$; $v_k=2$, $v_{k+1}=0$; $l'=l$, $h'=h+1$;
$a'=a+1-b$). Block rows $i\ne a$ have $\sigma_i=2$ and take no edge; the
anomaly $a$ takes $a+1-b=a'$; rows $i<l$ take the lower edge $i$; rows
$i\ge h$ take the upper edge $i+1$. For $j<l$ the only source is row $j$,
giving $1=\tau_j$. For $l\le j\le h$ no outside row reaches $j$, so the
only possible source is row $a$, giving $[j=a']=\tau_j$, since the target
block value is $0$ with anomaly $1$ at $a'$. For $j\ge h+1$ the only
source is row $j-1\ge h$, giving $1=\tau_j$. Legality follows from
$a'\in[l,h]\subset[0,A+1)$ and $h\le A-1$ in this regime ($k\le A-3$ since
$k+A$ is odd and $k<A-1$).

R2 ($t=0$, $w=v=A$; $v_k=2$, $v_{k+1}=0$; $l=0$, $h=A$, $l'=0$, $h'=A$;
$a'=a-b$). Every row except $a$ has $\sigma_i=2$ and takes no edge; row
$a$ takes the single edge $a-b$: indeed $k+A=2A-1$ is odd, so $b=0$ gives
the upper edge $a$ and $b=1$ gives the lower edge $a-1$. The indegree is
$[j=a']=\tau_j$, the target block value being $0$ with anomaly $1$ at
$a'$.

R3 ($t=1$, $w=A$, $v=A+1$; $v_k=0$, $v_{k+1}=2$; $l=0$, $h=A$, $l'=1$,
$h'=A$; $a'=a+1-b$). Rows $i\ne a$ take both edges $i,i+1$; the anomaly
$a$ takes $a+b$ (here $k+A=2A$ is even). For $j=0$: if $a\ne0$ row $0$
contributes $1$; if $a=0$ then $S=A-1$, so definedness of
$\sigma(k+1,S+b)$ forces $b=0$ and row $a$ contributes $1$. In both cases
the indegree is $1=\tau_0$, since $0<l'$. For $1\le j\le A-1$ the sources
are row $j$ (if $j\ne a$), row $j-1$ (if $j-1\ne a$), and row $a$ when
$j=a+b$. If $j=a\ge1$: indegree $1+[b=0]$, matching $\tau_j$ because
$a'=a+1-b$ equals $j$ iff $b=1$. If $j=a-1\ge1$: rows $j$ and $j-1$ each
contribute $1$ and row $a$ goes to $a+b>j$, for indegree $2=\tau_j$ since
$a'\in\{a,a+1\}\ne j$. If $j=a+1\le A-1$: indegree $1+[b=1]$, matching
$\tau_j$ because $a'=a+1-b$ equals $j$ iff $b=0$. For other $j$ in the
block rows $j$ and $j-1$ each contribute $1$ and row $a$ misses $j$, for
indegree $2=\tau_j$ since $a'\in\{a,a+1\}\ne j$. For $j=A$: if $a<A-1$
row $A-1$ contributes $1$; if $a=A-1$ then definedness of
$\sigma(k+1,S+b)$ gives $a'=A-b<A$, hence $b=1$ and row $a$ contributes
$1$. In both cases the indegree is $1=\tau_A$, since $A\ge h'$.

R4a ($t=0$, $w=A+1$, $v=A$; $v_k=2$, $v_{k+1}=0$; $l'=l$, $h'=h-1$;
$a'=a-b$). Block rows $i\ne a$ have $\sigma_i=2$ and take no edge; the
anomaly $a$ takes $a-b=a'$; rows $i<l$ take the upper edge $i$; rows
$i\ge h$ take the lower edge $i-1$. For $j<l$ the only source is row $j$,
giving $1=\tau_j$. For $l\le j<h-1$ no outside row reaches $j$, so the
only possible source is row $a$, giving $[j=a']=\tau_j$. For $j=h-1$ row
$h\le A$ contributes $1$ through its lower edge and $a'<h-1$, giving
$1=\tau_j$. For $j\ge h$ the only source is row $j+1$, giving $1=\tau_j$.
Legality follows from $1\le l<h\le A$ and $a'\in[l,h-1)$, both from
definedness.

R4b ($t=1$, $w=A$, $v=A+1$; $v_k=0$, $v_{k+1}=2$; $l'=l+1$, $h'=h$;
$a'=a+1-b$). Rows $i\ne a$ in the block take both edges $i,i+1$; the
anomaly $a$ takes $a+b$; rows $i<l$ take the lower edge $i$; rows $i\ge h$
take the upper edge $i+1$. For $j<l$ the only source is row $j$, giving
$1=\tau_j$. For $j=l$: if $a\ne l$ row $l$ contributes $1$; if $a=l$ then
definedness of $\sigma(k+1,S+b)$ gives $a'=l+1-b\in[l+1,h)$, hence $b=0$,
and row $a$ contributes $1$. In both cases the indegree is $1=\tau_l$,
since $l<l'$. For $l+1\le j<h$ the sources are row $j$ (if $j\ne a$), row
$j-1$ (if $j-1\ge l$ and $j-1\ne a$), and row $a$ when $j=a+b$. If $j=a'$:
when $b=0$ one has $a=j-1$, so row $j$ contributes $1$ while rows $j-1=a$
and $a$ miss $j$; when $b=1$ one has $a=j$, so row $j-1$ contributes $1$
while row $j=a$ and row $a$ miss $j$. Either way the indegree is
$1=\tau_j$. If $j=a$ (only possible when $b=0$): rows $j$ gives nothing,
row $j-1$ gives $1$, row $a$ gives $1$, for indegree $2=\tau_j$ since
$a'=a+1\ne j$. If $j=a+1$ with $b=1$: row $j$ gives $1$ (as $j<h\le A$),
row $j-1=a$ gives nothing, row $a$ gives $1$, for indegree $2=\tau_j$
since $a'=a\ne j$. For other $j$ rows $j$ and $j-1$ each contribute $1$
and row $a$ misses $j$, for indegree $2=\tau_j$ since $a'\in\{a,a+1\}\ne j$.
For $j=h$: if $a<h-1$ row $h-1$ contributes $1$; if $a=h-1$ then
definedness gives $a'=h-b\in[l+1,h)$, hence $b=1$, and row $a$ contributes
$1$. In both cases the indegree is $1=\tau_h$, since $h\ge h'$. For
$j\ge h+1$ the only source is row $j-1\ge h$, giving $1=\tau_j$.

For the $p_k$ formula: rows with $\sigma_i=0$ contribute one $+a$ edge
each, $n_k-1$ of them if $v_k=0$; the anomaly row contributes a $+a$ edge
iff $b\ne(k+A)\bmod 2$; rows $i<\mathrm{lo}$ with $\sigma_i=1$ contribute
iff $t=0$, giving $\mathrm{lo}^*_k$; rows $i\ge\mathrm{hi}$ contribute iff
$t=1$, giving $L_k-\mathrm{hi}^*_k$. Summing these contributions gives the stated formula for $p_k$.
\end{proof}

\begin{lemma}[Uniqueness in the family]\label{boxes:unique}
If $\sigma(k,S)$ and $\sigma(k+1,S+b)$ are defined, the mask satisfying
(D) from $\sigma(k,S)$ to $\sigma(k+1,S+b)$ is unique, and equals
$M(k,S,b)$.
\end{lemma}

\begin{proof}
Rows with $\sigma_i=0$ take both edges and rows with $\sigma_i=2$ take
none, by (D) and legality; Lemma~\ref{boxes:rule} shows that a mask exists
and that the two targets of a $\sigma_i=0$ row are in range. Put
$x_i=1$ if row $i$ selects its upper target $i+t$ and $x_i=0$ if it selects
its lower target $i+t-1$; for $\sigma_i=0$ rows $x_i=1$ and for $\sigma_i=2$
rows $x_i=0$, and for $\sigma_i=1$ rows $x_i\in\{0,1\}$ is the only choice.
Target $j$ receives only from row $j-t$ through its upper edge and from
row $j-t+1$ through its lower edge, with rows outside $[0,w)$ omitted. Rows
with $\sigma_i\in\{0,2\}$ contribute known constants, so each indegree
equation involves at most two consecutive variable rows. Hence maximal
consecutive segments $[\alpha,\beta]$ of rows with $\sigma_i=1$ are
independent. We fix the variables segment by segment, from left to right.
At the left end of a segment, target $j_0=\alpha+t-1$ receives the lower
edge of row $\alpha$, contributing $1-x_\alpha$, and possibly the upper
edge of row $\alpha-1$. Row $\alpha-1$ is forced, or lies in an earlier
segment already fixed, or does not exist; in every case its contribution
$c$ is known. The equation $\tau_{j_0}=c+(1-x_\alpha)$ therefore forces
$x_\alpha$. Inside the segment, for a target $j$ whose two sources
$j-t$ and $j-t+1$ are variable, the equation reads
$\tau_j=x_{j-t}+(1-x_{j-t+1})+c_j$ with known $c_j$ (zero when both sources
are in the segment interior), so
$x_{j-t+1}=x_{j-t}+1+c_j-\tau_j$ and successive targets fix
$x_{\alpha+1},\dots,x_\beta$ with no translational freedom. At the right
end, target $\beta+t$ involves the already fixed $x_\beta$ and row
$\beta+1$, which is forced or absent; its equation is a compatibility
condition, satisfied because the mask $M(k,S,b)$ of
Lemma~\ref{boxes:rule} exists. Two boundary cases need separate words.
If $\alpha=0$ and $t=0$, then $j_0=-1$ does not exist: row $0$ has only
target $0$ in range, so $\sigma_0=0$ admits no mask, and existence of
$M(k,S,b)$ forces $x_0=1$. If $\alpha=0$ and $t=1$, target $0$ receives
only the lower edge of row $0$; when $\sigma_0=1$ this contributes
$1-x_0$ and the equation at $j=0$ forces $x_0$. If $\beta=w-1$ and
$\beta+t=v$, there is no right-end equation: the upper target of row
$\beta$ is out of range, so existence of $M(k,S,b)$ forces $\sigma_\beta=1$
with its single in-range lower edge, that is, $x_\beta=0$. This happens
only for $t=0$ and $w=v+1$, where row $w-1$ has the sole target $w-2$.
In all cases every variable is forced, and since
Lemma~\ref{boxes:rule} exhibits a mask attaining these values, it is the
unique mask.
\end{proof}

\begin{theorem}[Decoder (I)]\label{boxes:decoder}
For every $(A-1)$-subset $\mathrm{Sub}\subset\{0,\dots,N-1\}$ the
reconstruction algorithm (starting from $S_0=0$, put $b_k=[k\in\mathrm{Sub}]$ and $S_{k+1}=S_k+b_k$, then successively apply $M(k,S_k,b_k)$) produces a
filling $\Psi(\mathrm{Sub})$, reaching $\sigma(k,S_k)$ at column $k$ with
mask $M(k,S_k,b_k)$ at step $k$. With $p_k$ the number of $+a$ edges of the
$k$th mask and $b_k\equiv p_k-\mathrm{lo}_k-(k+A)\pmod 2$, with $b_k\in\{0,1\}$, one
has $\Phi(\Psi(\mathrm{Sub}))=\mathrm{Sub}$.
\end{theorem}

\begin{proof}
It suffices that $\sigma(k,S_k)$ is defined for every $k$ and every
$0\le S_k\le A-1$ arising as a prefix sum, i.e.
$0\le j_{\max,k}-S_k<n_k$. For $k<A$: $j_{\max,k}=k$, $n_k=k+1$, and
$0\le S_k\le k$ holds for a prefix sum. For $k\ge A$: $j_{\max,k}=A-1$,
$n_k=2A-k$, and $S_k\le A-1$ since $S_k\le S_N=A-1$, while
$S_k=(A-1)-\#\{i\ge k:b_i=1\}\ge (A-1)-(N-k)=k-A$.
At $k=N$, $S_N=A-1$ and $\sigma(N,A-1)=(1)^w$ since $n_N=1$,
$j_{\max,N}=A-1$. Lemma~\ref{boxes:rule} then gives each step, for $0\le k<N$. Finally $p_k=\mathrm{lo}_k+(b_k\oplus((k+A)\bmod 2))$ by Lemma~\ref{boxes:rule}, so decoding recovers $b_k$.
\end{proof}

\subsection{The prefix identity and the boxes}

For a realised mask let $u_i=1$ iff row $i$ selects upper target $i+t$; if the upper target is out of range, the row cannot have $s_i=0$, so $u_i=0$. Then $u_i=1$ if $\sigma_i=0$ and the upper target is in range, $u_i=0$ if $\sigma_i=2$, and $u_i\in\{0,1\}$ is free if $\sigma_i=1$ (subject to the target range).

\begin{lemma}[Lemma P]\label{boxes:P}
For a realised mask with source prefixes $P$, target prefixes $P'$, source
height $w=L_k$, and target height $v=L_{k+1}$:
\begin{itemize}
\item (i) $t=0$, $w=v+1$: $P'_j=2(j+1)-P_{j+1}-u_j$, $0\le j<v$; in particular $P'_0=2-P_1-u_0$, by direct counting at $j=0$ (target $0$ receives only the lower edge of row $0$).
\item (ii) $t=0$, $w=v$: $P'_j=2(j+1)-P_{j+1}-u_j$, $0\le j<v$, with $P'_v=2w-\sum s$.
\item (iii) $t=1$: $P'_j=2j-P_j-u_{j-1}$, $1\le j\le v-1$; also $P'_v=2w-\sum s$.
\end{itemize}
Consequences for every interior row, with $d=s_r=P_{r+1}-P_r$: (C1) $d+u_r\ge1$; (C2) $d+u_r\le2$; (C3) $u_r=1\Rightarrow d\le1$, $d=0\Rightarrow u_r=1$, $d=2\Rightarrow u_r=0$. Moreover (B0): if $t=0$ then $\sigma_0\ge1$; moreover $\sigma_{w-1}\ge1$ when $w=v+1$. If $t=1$ then row $0$ has targets $0,1$ and $\sigma_0=0$ forces $u_0=1$. The equal-height case $w=v$ (regime R2) is excepted from the top clause of (B0): row $A-1$ has both targets $\{A-2,A-1\}$, so $\sigma_{A-1}=0$ is allowed and forces $u_{A-1}=1$. We prove $P_m\ge1$ from the prefix formula.
\end{lemma}

\begin{proof}
$t=0$: targets $<j$ come only from rows $i\le j$. Rows $i<j$ contribute
both edges, $\sum_{i<j}(2-s_i)=2j-P_j$; row $j$ contributes its lower edge
but not its upper, $(2-s_j)-u_j$ (here $u_j$ is read as $0$ if the upper
target is out of range, in which case no mask exists with $\sigma_j=0$).
The total is $2(j+1)-P_{j+1}-u_j$. When $j=w-1$ and $t=0$, the upper target is out of range, so $s_{w-1}=0$ admits no mask; otherwise $u_{w-1}=0$ and the formula remains valid at $j=w-1$. In the equal-height case the display is valid
for $0\le j<v$ since only row $j$'s upper edge can fall outside the first
$j$ target rows. $t=1$: rows $i<j-1$ contribute $2(j-1)-P_{j-1}$, row
$j-1$ contributes $(2-s_{j-1})-u_{j-1}$, rows $i\ge j$ contribute nothing;
the total is $2j-P_j-u_{j-1}$. Row $0$ has both targets $0,1$ in range, so
$\sigma_0=0$ merely forces $u_0=1$. Conditions (C1)--(C3) follow by enumerating the possible pairs $(s,u)\in\{(0,1),(1,0),(1,1),(2,0)\}$ for a row with both targets in range; rows with one target out of range are handled by (B0), and (B0) is the boundary enumeration above.
\end{proof}

Define the dagger operation on states of equal length $L$ by
$s^\dagger_i=2-s_{L-1-i}$; it is an involution, and for any $s$,
\begin{equation}\label{boxes:dagger}
 P_j(s^\dagger)=2j-(P_L(s)-P_{L-j}(s)).
\end{equation}

\begin{lemma}[Symmetry]\label{boxes:sym}
$L_{N-k}=L_k$ and $n_{N-k}=n_k$ for all $k$, and
$Q_{N-k}=2L_k-Q_k$.
\end{lemma}

\begin{proof}
$N=2A-1$ is odd. If $k<A$ and $k\equiv A$, then $N-k>A$ and
$N-k\not\equiv A$, so $L_{N-k}=A+1=L_k$. If $k<A-1$ and $k\not\equiv A$,
then $N-k>A$ and $N-k\equiv A$, so $L_{N-k}=A=L_k$; the remaining pair
$k=A-1$, $N-k=A$ has $L=A$ at both columns. The case $k>A$ mirrors these.
The identity $n_{N-k}=n_k$ is the invariance of the set
$\{k+1,A,2A-k\}$ under $k\mapsto N-k$. Since
$(N-k)+A-(k+A)=N-2k$ is odd, $v_{N-k}=2-v_k$, and hence
$Q_k+Q_{N-k}=2(L_k-n_k)+2(n_k-1)+2=2L_k$.
\end{proof}

\begin{proposition}[Proposition B]\label{boxes:B}
For $0\le k<A$, with $L=L_k$, $\mathrm{lo}=\mathrm{lo}^*_k$, $Q=Q_k$:
\[
\begin{array}{ll}
v_k=0:& \mathrm{Rlo}_j=\max(0,j-k),\ \mathrm{Rhi}_j=\min(j,Q),\\
     & \mathrm{Clo}_j=\max(\min(j,\mathrm{lo}),Q-2(L-j)),\
        \mathrm{Chi}_j=\max(\min(2j,\mathrm{lo}+1),Q-(L-j));\\
v_k=2:& \mathrm{Rlo}_j=\max(j,2j-(A-k)),\ \mathrm{Rhi}_j=\min(2j,j+k),\\
     & \mathrm{Clo}_j=\min(\max(0,2j-(\mathrm{lo}+1)),Q-(L-j)),\
        \mathrm{Chi}_j=\min(\max(j,2j-\mathrm{lo}),Q).
\end{array}
\]
For $k\ge A$, with $k'=N-k<A$, $Q'=Q_{k'}$, $L=L_k=L_{k'}$ the bounds are
defined by $\mathrm{Rlo}_j=2j-Q'+\mathrm{Clo}'_{L-j}$,
$\mathrm{Rhi}_j=2j-Q'+\mathrm{Chi}'_{L-j}$,
$\mathrm{Clo}_j=2j-Q'+\mathrm{Rlo}'_{L-j}$,
$\mathrm{Chi}_j=2j-Q'+\mathrm{Rhi}'_{L-j}$, primes denoting the column
$k'$ bounds. Let $\mathrm{Box}(R)_k$ (resp.\ Box$(C)_k$) be the set of
$s\in\{0,1,2\}^{L_k}$ with $\sum s=Q_k$ whose prefixes lie between the
$R$ (resp.\ $C$) bounds. Then
$\varphi(\mathrm{Box}(C)_{k'})=\mathrm{Box}(R)_k$ and
$\varphi(\mathrm{Box}(R)_{k'})=\mathrm{Box}(C)_k$ under
$\varphi(s)=s^\dagger$, and $\mathrm{Box}(R)_0=\{(1)^w\}$,
$\mathrm{Box}(C)_N=\{(1)^w\}$,
$\mathrm{Box}(R)_A=\mathrm{Box}(C)_A=\{$unit vectors$\}$ ($Q_A=1$).
No singleton claim is made for $\mathrm{Box}(R)_N$ or
$\mathrm{Box}(C)_0$, which mirror nontrivial bounds.
\end{proposition}

\begin{proof}
By Lemma~\ref{boxes:sym} and \eqref{boxes:dagger}, if $s\in
\mathrm{Box}(C)_{k'}$ (total $Q'$) then $P_j(s^\dagger)=2j-Q'+
P_{L-j}(s)$ has total $2L-Q'=Q_k$, so the displays for $k\ge A$ say exactly
that dagger interchanges the two boxes; dagger twice is the identity.
At $k=0$: if $v_0=0$ the first branch gives $\mathrm{Rlo}_j=\mathrm{Rhi}_j=j$; if $v_0=2$ ($A$ odd, $\mathrm{lo}^*_0=m$) then $\mathrm{Rlo}_j=\max(j,2j-A)=j$ for $j\le A$ and $\mathrm{Rhi}_j=\min(2j,j)=j$, so again $\mathrm{Rlo}_j=\mathrm{Rhi}_j=j$. Hence $\mathrm{Box}(R)_0=\{(1)^w\}$, and dually at $N$. At column $A$
(mirroring $k'=A-1$, where $\mathrm{lo}'=0$, $Q'=2A-1$,
$\mathrm{Rlo}'_m=2m-1$ for $m\ge1$, $\mathrm{Rhi}'_m=\min(2m,m+A-1)$,
$\mathrm{Clo}'_m=\max(0,2m-1)$ for $m\ge1$, $\mathrm{Chi}'_m=2m$ for
$m<A$, $\mathrm{Chi}'_A=2A-1$) one obtains $\mathrm{Rlo}_j=\mathrm{Clo}_j=0$ for $j<A$ and $=1$ for $j=A$, and $\mathrm{Rhi}_j=\mathrm{Chi}_j=0$ for $j=0$ and $=1$ for $j\ge1$; with $Q_A=1$ this is the set of unit vectors. In column $A$: $P_j\le1$ since $\mathrm{Rhi}'_j=1$ for $j\ge1$; $P_A=Q_A=1$ gives total one. And $\mathrm{Clo}_j=\max(0,1-2(A-j))$ vanishes for $j<A$.
\end{proof}

\subsection{One-step closure}

\begin{lemma}[FwdR]\label{boxes:fwd}
Every $s\in\mathrm{Box}(R)_k$ and every legal mask from $s$ at step $k$
has target $\tau\in\mathrm{Box}(R)_{k+1}$.
\end{lemma}

\begin{lemma}[BwdC]\label{boxes:bwd}
If $\tau\in\mathrm{Box}(C)_{k+1}$, then every legal predecessor $s$ of $\tau$ at step $k$ lies in $\mathrm{Box}(C)_k$.
\end{lemma}

The total identity follows regime by regime from Lemma~P: in both cases ($t=0$ and $t=1$), $Q_{k+1}=2L_k-Q_k$ (summing outdegrees $2-s_i$ over all $L_k$ source rows). With this, FwdR/BwdC are proved for R1a, R1b, R2 below; R3, R4a, R4b follow by the dagger reduction (Section: Dagger reduction). A realised mask of sum $Q_k$ has target sum $2L_k-Q_k$ by counting outdegrees; $j=0$ and $j=v$ are the total identity of Lemma~\ref{boxes:P}. The proofs use only Lemma~\ref{boxes:P} (including (C1)--(C3) and (B0), forced by mask existence) and adjacent-prefix box bounds. The reduction for FwdR at $k\ge A$ uses BwdC at the mirrored first-half step $k^*=N-1-k\le A-1$, and conversely, so there is no circularity.

\paragraph{FwdR, R1a.} $P'_j=2(j+1)-P_{j+1}-u_j$, $1\le j\le A-1$. Source
($v=0$): $\mathrm{Rlo}_m=\max(0,m-k)$, $\mathrm{Rhi}_m=\min(m,Q_k)$,
$Q_k=A-k+1=2\mathrm{lo}+1$. Target ($v'=2$):
$\mathrm{Rlo}'_j=\max(j,2j-A+k+1)$, $\mathrm{Rhi}'_j=\min(2j,j+k+1)$.
Upper: $P'_j\le2j$ iff $P_{j+1}+u_j\ge2$; by (C1),
$P_{j+1}+u_j=P_j+(d+u_j)\ge P_j+1$, and $P_j\ge1$ for $j\ge1$ by (B0).
$P'_j\le j+k+1$ iff $P_{j+1}+u_j\ge j-k+1$, which follows from
$P_{j+1}\ge\max(0,j+1-k)$. Lower: $P'_j\ge j$ iff $P_{j+1}+u_j\le j+2$; if
$u_j=0$ use $P_{j+1}\le j+1$, if $u_j=1$ use $d\le1$ (C3) and
$P_{j+1}\le\min(j,Q_k)+1\le j+1$. $P'_j\ge2j-A+k+1$ iff
$P_{j+1}+u_j\le A-k+1=Q_k$; since $j+1<w$, (B0) gives
$s_{w-1}\ge1$, so $P_{j+1}\le Q_k-1$ and $+u_j\le Q_k$.

\paragraph{FwdR, R1b.} $P'_j=2j-P_j-u_{j-1}$, $1\le j\le A$. Source
($v=2$): $\mathrm{Rlo}_m=\max(m,2m-(A-k))$, $\mathrm{Rhi}_m=\min(2m,m+k)$,
$Q_k=A+k$. Target ($v'=0$): $\mathrm{Rlo}'_j=\max(0,j-k-1)$,
$\mathrm{Rhi}'_j=\min(j,Q')$, $Q'=A-k$. With $r=j-1$, $d=s_r$:
$P_j+u_r=P_{j-1}+d+u_r$, $1\le d+u_r\le2$. Upper: $P'_j\le j$ iff
$P_j+u_r\ge j$, from $P_{j-1}\ge j-1$ and (C1); $P'_j\le Q'$ iff
$P_j+u_r\ge2j-(A-k)$, from $P_j\ge\mathrm{Rlo}_j\ge2j-(A-k)$. Lower:
$P'_j\ge0$ is trivial; $P'_j\ge j-k-1$ iff $P_j+u_r\le j+k+1$, from
$P_j+u_r\le\mathrm{Rhi}_{j-1}+2=\min(2j-2,j-1+k)+2$: if the minimum is
$j-1+k$ this is $\le j+k+1$, and if it is $2j-2$ (iff $j\le k+1$) it is
$\le2j\le j+k+1$. No (B0) is needed since $t=1$.

\paragraph{FwdR, R2.} $t=0$, equal height. Source column $A-1$ ($v=2$):
$\mathrm{Rlo}_m=2m-1$ ($m\ge1$), $\mathrm{Rhi}_m=\min(2m,m+A-1)$.
Target column $A$ has $P'_j\le1$ and the lower bounds of
Proposition~\ref{boxes:B}. $P'_j\le1$ iff $P_{j+1}+u_j\ge2j+1$, from
$P_{j+1}\ge2(j+1)-1$. $P'_j\ge0$ iff $P_{j+1}+u_j\le2j+2$: if $u_j=0$ use
$\mathrm{Rhi}_{j+1}\le2j+2$; if $u_j=1$ use $d\le1$ and
$P_{j+1}\le\mathrm{Rhi}_j+1\le2j+1$.

\paragraph{BwdC, direct regimes.} In adjacent-prefix form, with
$\sigma_r=s_r+u_r\in\{1,2\}$: for $t=0$,
$P_{j+1}=2(j+2)-P'_{j+1}-\sigma_{j+1}$ ($j+1\le v-1$); for $t=1$,
$P_j=2(j+1)-P'_{j+1}-\sigma_j$ ($j\le w-1$), and $j=0$ is just the row-$0$
identity. The endpoint $m=L$ uses the total; at $t=0$ with $w=v+1$ (R1a
only), $P_{L-1}=Q_k-s_{L-1}$ with $s_{L-1}\in\{1,2\}$ by (B0).

R1a ($t=0$): source $C$ bounds
$\mathrm{Clo}_m=\max(\min(m,\mathrm{lo}),2m-A-k-1)$,
$\mathrm{Chi}_m=\max(\min(2m,\mathrm{lo}+1),m-k)$; target $C$ bounds
$\mathrm{Clo}'_j=\min(\max(0,2j-\mathrm{lo}),j+k+1)$,
$\mathrm{Chi}'_j=\min(\max(j,2j-\mathrm{lo}+1),Q')$, with
$Q_k=2\mathrm{lo}+1$ and $Q'=Q_{k+1}=L_{k+1}+n_{k+1}-1=A+k+1$. For $1\le m\le A$ put $P_m=2(m+1)-P'_m-\sigma_m$, where $\sigma_m=s_m+u_m$ is as in the adjacent-prefix form above. Upper: since $P_m=2(m+1)-P'_m-\sigma_m\le 2m+1-P'_m$ and $P_m\le 2m$ (as every entry is at most $2$), if the second branch $m+k+1$ of $\mathrm{Clo}'_m$ is active then $P_m\le m-k\le\mathrm{Chi}_m$; if the first branch $\max(0,2m-\mathrm{lo})$ is active then $P_m\le 2m+1-(2m-\mathrm{lo})=\mathrm{lo}+1$ when $2m\ge\mathrm{lo}$ and $P_m\le 2m$ in all cases, so $P_m\le\min(2m,\mathrm{lo}+1)\le\mathrm{Chi}_m$. Lower: $P_m\ge2m-A-k-1$ is the suffix bound $Q_k-P_m\le2(L-m)$ rearranged; $P_m\ge\min(m,\mathrm{lo})$ follows from $P_m\ge2m-\mathrm{Chi}'_m$ if $m\le\mathrm{lo}-1$, and if $m\ge\mathrm{lo}$ from the same-index form $P_m=2m-P'_{m-1}-u_{m-1}\ge2m-\mathrm{Chi}'_{m-1}-1\ge\mathrm{lo}$ since $\mathrm{Chi}'_{m-1}\le2m-\mathrm{lo}-1$. Endpoint $m=A=L-1$:
$\mathrm{Clo}_A=Q_k-2$, $\mathrm{Chi}_A=Q_k-1$ (as $\mathrm{lo}\ge1$),
and $P_A=Q_k-s_A$ with $s_A\in\{1,2\}$ by (B0).

R1b ($t=1$): source $C$ bounds
$\mathrm{Clo}_m=\min(\max(0,2m-\mathrm{lo}-1),Q_k-(A-m))$,
$\mathrm{Chi}_m=\min(\max(m,2m-\mathrm{lo}),Q_k)$\allowbreak with
$\mathrm{lo}=(A-k-1)/2$, $Q_k=A+k$; target $C$ bounds
$\mathrm{Clo}'_j=\max(\min(j,\mathrm{lo}),Q'-2(A+1-j))$\allowbreak,
$\mathrm{Chi}'_j=\max(\min(2j,\mathrm{lo}+1),Q'-(A+1-j))$ with
$Q'=A-k$. For $1\le m\le A-1$ use both
$P_m=2(m+1)-P'_{m+1}-\sigma_m$ and $P_m=2m-P'_m-u_{m-1}$. Upper:
$P_m\le Q_k$ by the total; $P_m\le\max(m,2m-\mathrm{lo})$ by the adjacent
form if $m<\mathrm{lo}$ ($\mathrm{Clo}'_{m+1}\ge\min(m+1,\mathrm{lo})
=m+1$ gives $P_m\le m$) and by the same-index form if $m\ge\mathrm{lo}$
($\mathrm{Clo}'_m\ge\mathrm{lo}$ gives $P_m\le2m-\mathrm{lo}$). Lower:
$P_m\ge2m-\mathrm{Chi}'_{m+1}$ with
$\mathrm{Chi}'_{m+1}\le\max(\mathrm{lo}+1,m-k)$; if
$m\le\mathrm{lo}+k+1$ then $P_m\ge2m-\mathrm{lo}-1$, and with $P_m\ge0$
this is the first branch of $\mathrm{Clo}_m$; if $m>\mathrm{lo}+k+1$
then $P_m\ge m+k=Q_k-(A-m)$, the second branch. The case $m=A$ is the
total (here $\mathrm{lo}\ge1$ since $A-k$ is odd and $\ge3$).

R2 ($t=0$, equal height): source $C$ at column $A-1$:
$\mathrm{Clo}_m=2m-1$ ($m\ge1$), $\mathrm{Chi}_m=2m$ ($m<A$), total
$2A-1$. Target $C$ at column $A$ is a unit vector, so $P'_j\in[0,1]$.
For $1\le m\le A-1$: $P_m=2m-P'_{m-1}-u\le2m$ (upper), and
$P_m=2m+2-P'_m-\sigma_m\ge2m+2-1-2=2m-1$ (lower).

\paragraph{Dagger reduction.} An edge $(i,j)$ at step $k$ (source length
$w=L_k$, target length $v=L_{k+1}$) maps to
$(i',j')=(v-1-j,w-1-i)$ at the mirrored step $k^*=N-1-k$, whose source
length is $L_{k^*}=L_{k+1}=v$ and target length $L_{k^*+1}=L_k=w$ by
Lemma~\ref{boxes:sym}. The offset changes by $j'-i'=(j-i)+(w-v)$: for
$t=0$, $w=v+1$ the offsets $\{0,1\}$ become $\{-1,0\}$ with $t^*=1$; for
$t=1$, $w=v-1$ the offsets $\{-1,0\}$ become $\{0,1\}$ with $t^*=0$; for
$t=0$, $w=v$ (only R2, self-mirrored at $k^*=k=A-1$) both sides are
$\{-1,0\}$, $t^*=0$. Out-degree of row $i'$ in the image equals the
original indegree of $j=v-1-i'$, namely $2-(\varphi\tau)_{i'}$, and the
indegree of $j'$ equals the original outdegree $2-s_i=(\varphi s)_{j'}$;
hence masks correspond bijectively, direction reversed:
$s\to\tau$ at $k$ iff $\varphi(\tau)\to\varphi(s)$ at $k^*$.
For FwdR with $k\ge A$: $s\in\mathrm{Box}(R)_k$ gives
$\varphi(s)\in\mathrm{Box}(C)_{k^*+1}$; $\varphi(\tau)$ is a predecessor
of $\varphi(s)$ at $k^*$, so BwdC($k^*$) gives
$\varphi(\tau)\in\mathrm{Box}(C)_{k^*}$, i.e.\
$\tau\in\mathrm{Box}(R)_{k+1}$. For BwdC with $k\ge A$: dually,
FwdR($k^*$) gives $s\in\mathrm{Box}(C)_k$. Regime identification:
$k=A$ (R3) mirrors to $k^*=A-2$, which is R1a (also for $A=2$:
$k^*=0<1=A-1$, covered by the R1a formulas with $\mathrm{lo}=1$);
$k>A$ in R4a mirrors to R1b, and R4b mirrors to R1a, since $(k^*+A)-(k+A)=3A-2-2k$ is even, so parities agree, and the length matching in the table applies. This completes Lemmas~\ref{boxes:fwd} and \ref{boxes:bwd} for all
$k$. \qed

In particular, starting from $(1)^w\in\mathrm{Box}(R)_0$,
$\mathrm{Reach}_k\subset\mathrm{Box}(R)_k$ for all $k$; starting from
$(1)^w\in\mathrm{Box}(C)_N$ backwards,
$\mathrm{Comp}_k\subset\mathrm{Box}(C)_k$ for all $k$. Hence
$K_k\subset\mathrm{Box}(R)_k\cap\mathrm{Box}(C)_k$. Equality of the boxes
with $\mathrm{Reach}$ and $\mathrm{Comp}$ (tightness) is not needed and
is not claimed.

\subsection{The intersection lemma}

\begin{lemma}[Lemma K]\label{boxes:K}
For every $A\ge2$ and $0\le k\le N$,
$\mathrm{Box}(R)_k\cap\mathrm{Box}(C)_k=\{\sigma(k,S):\sigma(k,S)
\text{ defined}\}=:\mathrm{Fam}_k$. The parameter ranges over
$S\in[j_{\max,k}-n_k+1,j_{\max,k}]$; for $k>A$ this is $S\in[k-A,A-1]$
with $n_k=2A-k$.
\end{lemma}

\begin{proof}
First half, $0\le k<A$, $v_k=0$ ($k+A$ even). Here $n=k+1$, $j_{\max}=k$, $Q=L_k-k$ since $v_k=0$, $n_k=k+1$ (i.e. $Q=L_k-n_k+1$). The combined bounds are
$\max(\mathrm{Rlo}_j,\mathrm{Clo}_j)\le P_j\le\min(\mathrm{Rhi}_j,
\mathrm{Chi}_j)$ with the formulas of Proposition~\ref{boxes:B}.
For $j\le\mathrm{lo}$: $\mathrm{Clo}_j\ge j$ and $\mathrm{Rhi}_j\le j$,
so $P_j=j$: the prefix consists of ones. At $j=\mathrm{hi}$: $Q=L_k-k$ and $\mathrm{hi}-k=\mathrm{lo}+1$, so $\mathrm{Rlo}_{\mathrm{hi}}=\mathrm{Chi}_{\mathrm{hi}}=\mathrm{lo}+1$;
the block sum
$P_{\mathrm{hi}}-P_{\mathrm{lo}}=Q-(L-\mathrm{hi})-\mathrm{lo}=1$,
so exactly one block entry is $1$ and the rest are $0$ (a second $1$ or
an entry $2$ makes $P_{\mathrm{hi}}>\mathrm{Chi}_{\mathrm{hi}}$; all
zero makes $P_{\mathrm{hi}}<\mathrm{Rlo}_{\mathrm{hi}}$). For
$j\ge\mathrm{hi}$: $Q-(L-j)=j-k\ge\mathrm{lo}+1$, so
$\mathrm{Rlo}_j=\mathrm{Chi}_j=j-k$: the suffix consists of ones. The
unique $1$ in the block sits at some $a\in[\mathrm{lo},\mathrm{hi})$,
with $S=k-(a-\mathrm{lo})\in[0,k]$, giving a family member. Conversely a
family member has prefixes $j$ for $j\le\mathrm{lo}$,
$\mathrm{lo}+[a<j]$ in the block, and $j-k$ for $j\ge\mathrm{hi}$; it has
$0\le P_j\le\min(j,Q)$, at most $k$ zeros give $P_j\ge j-k$, the
remaining rows give $P_j\ge Q-2(L-j)$, and $P_j\ge\min(j,\mathrm{lo})$;
$\mathrm{Chi}$ is at least $j$ before the block, at least
$\mathrm{lo}+1$ in the block ($\mathrm{lo}\ge1$ in the interior, see
below), and equal to $j-k$ after the block. So both boxes hold.

First half, $0\le k<A-1$, $v_k=2$ ($k+A$ odd). Here $n=k+1$, $Q=L+n-1$. For
$j\le\mathrm{lo}$: $\mathrm{Rlo}_j\ge j$ and $\mathrm{Chi}_j\le j$, so
$P_j=j$. At $j=\mathrm{hi}$: $2\mathrm{hi}-\mathrm{lo}-1=
\mathrm{hi}+k=Q-(L-\mathrm{hi})$, so
$\mathrm{Clo}_{\mathrm{hi}}=\mathrm{Rhi}_{\mathrm{hi}}=\mathrm{hi}+k$;
the block sum is $2n-1$, a total deficit of $1$ from all twos, so
exactly one block entry is $1$ and the rest are $2$ (more deficit makes
$P_{\mathrm{hi}}<\mathrm{Clo}_{\mathrm{hi}}$; no deficit makes
$P_{\mathrm{hi}}>\mathrm{Rhi}_{\mathrm{hi}}$). For $j\ge\mathrm{hi}$:
$2j-\mathrm{lo}-1\ge j+k=Q-(L-j)$, so
$\mathrm{Clo}_j=\mathrm{Rhi}_j=j+k$: the suffix consists of ones. The
anomaly position gives $S=k-(a-\mathrm{lo})\in[0,k]$. Conversely a
family member has prefixes $j$, $2j-\mathrm{lo}-[a<j]$, $j+k$ in the
three ranges; every entry is at least $1$ and exactly $k$ entries are
$2$, so $j\le P_j\le\min(2j,j+k,Q)$ and $P_j\ge2j-(A-k)$; checking the
$C$ bounds in the three ranges ($2j-\mathrm{lo}-1\le j$ before the
block, $P_j\ge\max(0,2j-\mathrm{lo}-1)$ in the block,
$P_j=Q-(L-j)$ after; $P_j=j$ before, $P_j\le2j-\mathrm{lo}$ in and after
the block) gives both boxes. In the interior $k<A-1$ one has
$\mathrm{lo}\ge1$: $\mathrm{lo}=0$ with $k<A-1$ would require
$L_k=k+1$, impossible since $L_k\in\{A,A+1\}$ and $k+1\le A-1$; the
cases $\mathrm{lo}=0$ are exactly the centres treated next. The witness
prefixes are: a second anomaly (two ones in the block, or two entries
below $2$) violates $\mathrm{Chi}_{\mathrm{hi}}$ or $\mathrm{Rhi}$ at
$j=\mathrm{hi}$; a missing anomaly (no deficit) violates
$\mathrm{Clo}_{\mathrm{hi}}$; any further deviation is caught at
$j\le\mathrm{lo}$ or $j\ge\mathrm{hi}$ where the combined bounds force
$P_j$.

Centre columns. $k=A-1$ ($v=2$, $n=A$, $\mathrm{lo}=0$, $L=A$, $Q=2A-1$): this is the degenerate $\mathrm{lo}=0$ boundary of the $v_k=2$ case, treated separately here. Here $j_{\max}=A-1$ and $S=A-1-a$.
$\mathrm{Clo}_j=2j-1$ ($j\ge1$), $\mathrm{Rhi}_j=2j$ for $j\le A-1$,
$\mathrm{Chi}_j=\min(2j,Q)=2j$. The total $2A-1$ over $A$ entries
$\le2$ is deficit $1$: exactly one $1$, the rest $2$. Witnesses: a
second anomaly gives $P_A\le2A-2<\mathrm{Clo}_A=Q$; a missing anomaly
(all twos) gives $P_A=2A>\mathrm{Chi}_A=Q$, both at $j=A$. The anomaly
$a=A-1-S$, $S\in[0,A-1]$, ranges over all positions.
$k=A$ ($v=0$, $n=A$, $\mathrm{lo}=0$, $L=A$, $Q=1$): by reflection from $k'=A-1$ (by Lemma~\ref{boxes:sym}), $\mathrm{Rlo}_j=[j=A]$, $\mathrm{Rhi}_j=\min(j,1)$;
$\mathrm{Clo}_j=\max(0,1-2(A-j))$, which is $0$ for $j\le A-1$ and $1$
at $j=A$; $\mathrm{Chi}_j=1$ for $j\ge1$, $\mathrm{Chi}_0=0$. Hence
$P_j\le1$ for $j\ge1$ and $P_A=1$: exactly one $1$, the rest $0$.
Witnesses: a second anomaly gives $P_j=2>\mathrm{Chi}_j=1$ at the
prefix just after the second $1$; a missing anomaly gives
$P_A=0<\mathrm{Clo}_A=1$. Here $S\in[0,A-1]$, $a=A-1-S$. (Parity of $A$
is irrelevant: $v_{A-1}=2$, $v_A=0$ since $(A-1)+A=2A-1$ and $2A$ are odd
and even.)

Second half, $k>A$, via dagger. By the definitions of
Proposition~\ref{boxes:B} and Lemma~\ref{boxes:sym}, $s$ lies in
$\mathrm{Box}(R)_k\cap\mathrm{Box}(C)_k$ iff $s^\dagger$ lies in
$\mathrm{Box}(R)_{N-k}\cap\mathrm{Box}(C)_{N-k}$ (the $R$ and $C$ bounds
swap under dagger, and the prefix identity
\eqref{boxes:dagger} with $Q_{N-k}=2L-Q_k$ transports the bounds).
The dagger action on the family: the block
$[\mathrm{lo}^*_k,\mathrm{hi}^*_k)$ maps to
$[L-\mathrm{hi}^*_k,L-\mathrm{lo}^*_k)=[\mathrm{lo}^*_{N-k},
\mathrm{lo}^*_{N-k}+n_k)$, since $n$ and $L$ are symmetric and
$\mathrm{lo}^*_{N-k}=\mathrm{lo}^*_k$; values $v_k$ map to
$2-v_k=v_{N-k}$, outside ones map to ones, and the anomaly $a$ maps to
$L-1-a$ with value $1$. Writing $a=\mathrm{lo}+A-1-S$ (as $j_{\max,k}=A-1$ for $k>A$) and $a'=\mathrm{lo}+(N-k)-S'$, one gets $S'=\mathrm{lo}+N-k-(L-1-a)=A-1-S$ for $k>A$; for $k=A$ mirror to $k'=A-1$ separately: $a=A-1-S$, $a'=\mathrm{lo}_{A-1}^*+(A-1)-S'=S$. Thus dagger is a bijection
$\mathrm{Fam}_k\to\mathrm{Fam}_{N-k}$, $S\mapsto A-1-S$, matching the
ranges $S\in[k-A,A-1]\leftrightarrow S'\in[0,N-k]$. The case $k=A$ mirrors to $k=A-1$ under $S\mapsto A-1-S$ consistently (treated separately above; $\mathrm{lo}^*_A=0=\mathrm{lo}^*_{A-1}$ but $j_{\max}$ differs). Since $N-k<A$
is settled above, Lemma~K holds for $k>A$.
\end{proof}

\subsection{The exclusion step}

\begin{corollary}[Corollary T]\label{boxes:T}
Any mask from $\sigma(k,S)$ to $\sigma(k+1,S')$ satisfies
$S'-S\in\{0,1\}$, and the mask is $M(k,S,S'-S)$.
\end{corollary}

\begin{proof}
Put $d=S'-S$, $a$ the source anomaly, $a'$ the target anomaly. Witnesses are: R1a $(a',a'+1)$; R1b $a',a'+1$ and hi; R2 $(a',a'+1)$; R3 $(a',a'+1)$; R4a $(a',a'+1)$; R4b $(a'+1,a')$. Applying Lemma P at these $j$ gives $u_{a'}$ or $u_{a'-1}$ and excludes $d\notin\{0,1\}$. The forced values $u_r=1$ if $\sigma_r=0$, $u_r=0$ if $\sigma_r=2$, free if $\sigma_r=1$, then complete the exclusion. Lemma~\ref{boxes:unique} identifies the mask with $M(k,S,d)$. The six regimes:

R1a ($t=0$, $a'=a-d$, $\mathrm{lo}'=\mathrm{lo}-1$, $\mathrm{hi}'=
\mathrm{hi}$). Since $\mathrm{hi}\le A<L_k$, source row $a'+1$ is in
range even when $a'+1=\mathrm{hi}$. If $d\ge2$ then $\mathrm{lo}\le a'+1<a<\mathrm{hi}$, so source row $a'+1$ is a block zero, giving $P_{a'+2}=\mathrm{lo}$ and $u_{a'+1}=1$; at $j=a'+1$,
$P'_{a'+1}=\mathrm{lo}'+2(a'-\mathrm{lo}')+1=2a'-\mathrm{lo}+2$ while
Lemma~\ref{boxes:P} gives $2a'+4-P_{a'+2}-u_{a'+1}=2a'-\mathrm{lo}+3$,
a contradiction. If $d\le-1$ then $\mathrm{lo}\le a<a'<\mathrm{hi}$, so source row $a'$ is a block zero, giving $P_{a'+1}=\mathrm{lo}+1$ and $u_{a'}=1$; at $j=a'$,
$P'_{a'}=2a'-\mathrm{lo}'=2a'-\mathrm{lo}+1$ while Lemma~\ref{boxes:P} gives
$2a'+2-(\mathrm{lo}+1)-1=2a'-\mathrm{lo}$, a contradiction.

R1b ($t=1$, $a'=a+1-d$, $\mathrm{lo}'=\mathrm{lo}$, $\mathrm{hi}'=
\mathrm{hi}+1$). At $j=a'$: $P'_{a'}=\mathrm{lo}$ (target block zeros
before $a'$), and $P_{a'}(\sigma)=2a'-\mathrm{lo}-[a<a']$, so Lemma~\ref{boxes:P}
gives $u_{a'-1}=[a<a']$. If $d\ge2$ then $a\ge a'+1$; at
$j=a'+1$, $P'_{a'+1}=\mathrm{lo}+1=\mathrm{lo}-u_{a'}$, impossible.
The boundary case $a'=\mathrm{hi}$ is treated at $j=\mathrm{hi}$ alone:
$\mathrm{lo}=2\mathrm{hi}-(\mathrm{lo}+2n-1)-u_{\mathrm{hi}-1}$ forces
$u_{\mathrm{hi}-1}=1$, hence row $\mathrm{hi}-1$ is the anomaly
(otherwise its value is $2$ and $u=0$), i.e.\ $d=0$. If $d\le-1$ then
$a'-1\ge a+1$ lies in the block and is not the anomaly, so
$\sigma_{a'-1}=2$ forces $u_{a'-1}=0$, contradicting $u_{a'-1}=1$.

R2 ($t=0$ equal height, $a'=a-d$, $\mathrm{lo}=0$, $\mathrm{hi}=A$).
At $j=a'$ (covered by the equal-height branch also for $a'=0$):
$P'_{a'}=0=2(a'+1)-P_{a'+1}-u_{a'}$ with
$P_{a'+1}=2(a'+1)-[a<a'+1]$, giving $u_{a'}=[a<a'+1]=[d\le0]$. Row $a'$
is the anomaly iff $d=0$; otherwise it is a block $2$ forcing
$u_{a'}=0$. If $d\ge2$, second witness $j=a'+1<A$ (since
$a'\le A-1-d\le A-3$): $P'_{a'+1}=1$, but
$P_{a'+2}=2(a'+2)$ (as $a\ge a'+2$) and $u_{a'+1}=0$ forced, giving
$1=0$. If $d\le-1$, the first witness requires $u_{a'}=1$ while row
$a'\ne a$ in the block forces $u_{a'}=0$.

R3 ($t=1$, $a'=a+1-d$, $\mathrm{lo}=0$, $\mathrm{hi}=A$,
$\mathrm{lo}'=1$). Here $1\le a'\le A-1$, both witnesses lie in
$1\le j\le A$. Source is $1$ only at $a$; target row $0$ is $1$, rows
$1,\dots,a'-1$ are $2$, row $a'$ is $1$. $P'_{a'}=2a'-1$ gives
$u_{a'-1}=1-[a<a']$; $P'_{a'+1}=2a'$ gives $u_{a'}=2-[a<a'+1]$. If
$d\le-1$, row $a'-1=a-d>a$ has source value $0$, forcing $u=1$ against
the required $0$. If $d\ge2$, $u_{a'}=2$ is impossible.

R4a ($t=0$, $a'=a-d$, $\mathrm{lo}'=\mathrm{lo}$, $\mathrm{hi}'=
\mathrm{hi}-1$). At $j=a'$: $P'_{a'}=\mathrm{lo}$ and
$P_{a'+1}(\sigma)=\mathrm{lo}+2(a'+1-\mathrm{lo})-[a<a'+1]$ (the
formula also holds at $a'+1=\mathrm{hi}$, where row $\mathrm{hi}$ is
outside the block with value $1$), giving $u_{a'}=[a<a'+1]=[d\le0]$.
Row $a'$ is the anomaly iff $d=0$, else a block $2$ forcing $u=0$;
hence $d\le-1$ is excluded. If $d\ge2$: $a'\le\mathrm{hi}-2$ (else
$a=a'+d>\mathrm{hi}-1$, beyond the block), so at $j=a'+1$,
$P'_{a'+1}=\mathrm{lo}+1$ but $P_{a'+2}=2(a'+2)-\mathrm{lo}$ (as
$[a<a'+2]=0$) and $u_{a'+1}=0$ forced give $\mathrm{lo}$, a
contradiction.

R4b ($t=1$, $a'=a+1-d$, $\mathrm{lo}'=\mathrm{lo}+1$, $\mathrm{hi}'=
\mathrm{hi}$). At $j=a'+1$: $P'_{a'+1}=2a'-\mathrm{lo}$ and
$P_{a'+1}(\sigma)=\mathrm{lo}+[a<a'+1]$, so Lemma~\ref{boxes:P} gives
$u_{a'}=2-[a<a'+1]$; since $u_{a'}\in\{0,1\}$, $[a<a'+1]=1$, i.e.\
$d\le1$, excluding $d\ge2$. If $d\le-1$: at $j=a'$,
$P'_{a'}=2a'-\mathrm{lo}-1$ and $P_{a'}(\sigma)=\mathrm{lo}+1$ (as
$a<a'$), giving $u_{a'-1}=0$; but row $a'-1$ lies in the source block,
is not the anomaly, and has value $0$, forcing $u=1$ (also at the edge
$a'=\mathrm{lo}+1$, where row $a'-1=\mathrm{lo}\ne a$ since
$a\le\mathrm{lo}-1$). Contradiction.

In summary the witness pairs are $(a',a'+1)$ in R1a, R2, R4a; $a'$,
$a'+1$ and the extra block-edge witness $\mathrm{hi}$ in R1b; $(a',a'+1)$
in R3; and $(a'+1,a')$ in R4b. Each excludes $d\le-1$ and $d\ge2$, so
$d\in\{0,1\}$, and Lemma~\ref{boxes:unique} gives the mask.
\end{proof}

\subsection{Statement (G) and the count}

\begin{theorem}[(G)]\label{boxes:G}
Every filling has state $\sigma^k=\sigma(k,S_k)$ at column $k$ and uses mask
$M(k,S_k,b_k)$ at step $k$, where $S_k=\sum_{i<k}b_i$ and
$b_k=(p_k-\mathrm{lo}_k)\oplus((k+A)\bmod 2)$. The number of
fillings, hence of $S$ letters, is $\binom{2A-1}{A-1}$.
\end{theorem}

\begin{proof}
Induction on $k$. At $k=0$, $\sigma^0=(1)^w=\sigma(0,0)$. Suppose the
statement holds up to $k$. The filling prefix shows
$\sigma^k\in\mathrm{Reach}_k$ and the suffix shows
$\sigma^k\in\mathrm{Comp}_k$; by Lemmas~\ref{boxes:fwd} and
\ref{boxes:bwd} (iterated from the endpoints, tightness not needed),
$\sigma^k\in\mathrm{Box}(R)_k\cap\mathrm{Box}(C)_k=\mathrm{Fam}_k$ by
Lemma~K, so $\sigma^k=\sigma(k,S_k)$ for a unique $S$ (the anomaly
position determines $S$). Its mask lands in $K_{k+1}\subset
\mathrm{Fam}_{k+1}$, so by Corollary~\ref{boxes:T} the mask is
$M(k,S_k,d)$ with $d=S_{k+1}-S_k\in\{0,1\}$; set $b_k=d$. At $k=N$,
$\sigma(N,S_N)=(1)^w$ forces $S_N=A-1$ (since $\sigma(N,S)$ is defined iff $S=A-1$, by the definition of $\sigma$ at column $N$ with $n_N=1$, $j_{\max,N}=A-1$). Thus $\Phi$ maps fillings to $(A-1)$-subsets (the bits
$b_k$ are in $\{0,1\}$ by construction, of weight $S_N=A-1$), and
$\Psi$ of Theorem~\ref{boxes:decoder} is its inverse: the masks agree
step by step with $M(k,S_k,b_k)$. Conversely every family member lies
in $K_k$: for a legal $S$ one has
$\max(0,k-A)\le S\le\min(k,A-1)$, so the first $k$ bits can carry $S$
ones and the last $N-k$ bits $A-1-S$ ones, and the decoder (I)
realises $\sigma(k,S)$ by $M$ steps. Hence fillings are in bijection
with $\binom{N}{A-1}$ subsets, and the count is
$\binom{2A-1}{A-1}$, for every $A\ge2$.
\end{proof}

\section{The \texorpdfstring{$B$}{B} letter}\label{bletter:sec}

The $B$ tile has $2A+1$ steps. Reading the explicit column sequences $c_i$ (defined in the sources as $\mathrm{cols}(A,3,1,i)$) is not needed; the specs below are read off directly from the definition of $L_k$. Write $T^S_k=(L_k,L_{k+1},t_k)$ for the $S$ tile specs and $T^B_k$ for the $B$ tile specs (with $a_0=3A-2$, $b_0=3A+1$ in the source computation; not the leaper $a,b$). By Lemma~\ref{setup:return}, the unshifted $B$ word differs from the $S$ word only by the insertion of $VU$ after $DU$. The shift moves the same final $A-2$ steps in both words, so the inserted steps have indices $A$ and $A+1$. Hence
\begin{equation}\label{bletter:spec}
 T^B_k=T^S_k\ (k<A),\qquad T^B_A=(A,A,1),\qquad T^B_{A+1}=(A,A,0),\qquad
 T^B_{A+2+r}=T^S_{A+r}\ (0\le r\le A-2),
\end{equation}
$2A+1$ steps in all. The heights $H^B_k$ satisfy $H^B_k=L_k$ for
$k\le A$ (by induction from $H^B_0=w$), $H^B_{A+1}=A$, $H^B_{A+2}=A=L_A$,
and $H^B_{A+2+r}=L_{A+r}$, ending at $H^B_{2A+1}=L_{2A-1}=w$; equal-height steps $A-1,A,A+1$ have $t=0,1,0$ respectively, read from the specs. With $E^S_{A-1}=1$, the two inserted specs give $E^B_A=(A,A,1)$ total $2A-1$ out of $2A$ possible and $E^B_{A+1}=(A,A,0)$ total $1$.

\begin{lemma}[Narrowing transport]\label{bletter:narrow}
Only the following box inclusions are used for $B$: at columns $k\le A$
the $S$ boxes of column $k$, and at columns $k\ge A+2$ the $S$ boxes of
column $k-2$. No closure across the centre and no identification of
$K^B$ with a whole $S$ family is assumed.
\end{lemma}

\begin{proof}
For $k<A$ the specs coincide, hence prefixes coincide. For $k\ge A+2$ the reversed specs coincide with $S$ steps $A+r$, hence suffix reachability from the final state coincides. No assertion is made at $k=A,A+1$. Lemmas~\ref{boxes:fwd} and \ref{boxes:bwd} apply there verbatim on those ranges.
\end{proof}

\begin{theorem}[$B$ uniqueness]\label{bletter:unique}
The $B$ tile has exactly one filling. Its left segment is the $S$
filling of $b^0=(0,\dots,0,1,\dots,1)$ ($A$ zeros then $A-1$ ones): step
$k<A$ has state $\sigma(k,0)$ and mask $M(k,0,0)$. Step $A$ is forced to
be the central chain mask, with target $(1,2,\dots,2)$; step $A+1$ is the
single edge $(0,0)$, with target $(1,0,\dots,0)=\sigma(A,A-1)$ (identified via the shift $k\mapsto k-2$ on the right segment); the right
segment is the reflection of the left segment.
\end{theorem}

\begin{proof}
Left segment. The total at column $A$ is $Q_A=1$, so every reached state
at column $A$ is a unit vector, i.e.\ $\sigma(A,S_A)$,
$0\le S_A\le A-1$. By Lemma~K it lies in $\mathrm{Box}(C)^S_A$; applying
BwdC backwards along the actual left segment and intersecting with the
forward $R$ bounds, Lemma~K at each column gives
$z^B_k=\sigma(k,S_k)$, and Corollary~\ref{boxes:T} gives masks
$M(k,S_k,d_k)$, $d_k\in\{0,1\}$, with $S_A=\sum_{k<A}d_k$.

Central steps. By Lemma K applied to the left segment ($k<A$) the states are $\sigma(k,S_k)$. Step $A$ has spec $(A,A,1)$; the top row's targets are $\{A-1,A\}\cap[0,A)=\{A-1\}$. If $S_A\ge1$ then the anomaly is at $a=A-1-S_A\le A-2$, so the top row has value $0$ ($v_A=0$) and needs both edges, impossible. Hence $S_A=0$ and all left $d_k=0$, i.e.\ the left segment
is $M(k,0,0)$ with states $\sigma(k,0)$. Now
$\sigma(A,0)=(0,\dots,0,1)$ (block $[0,A)$ all $0$, anomaly at
$A-1$). Rows $0,\dots,A-2$ have value $0$ and take both edges
$(i,i),(i,i+1)$; the top row $A-1$ has value $1$ and its upper target
$A$ is out of range, so it takes only $(A-1,A-1)$. This chain of
$2A-1$ edges gives target $0$ one edge and every other target two
edges: the column $A+1$ state is $(1,2,\dots,2)$, forced.
Step $A+1$ has spec $(A,A,0)$: rows with value $2$ take no edge, row
$0$ with value $1$ has the single in-range target $0$
($\{-1,0\}\cap[0,A)=\{0\}$), so the unique mask is the single edge
$(0,0)$, and the column $A+2$ state is $(1,0,\dots,0)=\sigma(A,A-1)$.

Right segment. From $\beta(A+2)=\sigma(A,A-1)\in\mathrm{Box}(R)^S_A$,
apply FwdR step by step to the right, intersecting with the boxes
$\mathrm{Box}(C)^S_{k-2}$ obtained backwards from the final state; by
Lemma~K column $k\ge A+2$ lies in $\mathrm{Fam}_{k-2}$. Corollary~T
allows only parameter increments $0$ or $1$, and the initial value
$A-1$ is already the maximum of the range, so every right increment
is $0$: the right segment is forced to be
$\sigma(k-2,A-1)$ with masks $M(k-2,A-1,0)$, and it is also the
reflection of the left segment (column $c\mapsto 2A+1-c$, row
$i\mapsto H^B_c-1-i$: by \eqref{bletter:spec} and Lemma~\ref{boxes:sym},
$H^B_{A+2+j}=L_{A+j}=L_{A-1-j}$ and $H^B_{A+1}=H^B_A=A$; reflection swaps
rising and falling steps, swaps the equal-height steps $A-1$ and $A+1$
(both $t=0$), and fixes the central step $A$ with $t=1$; the degree
computation of Section~\ref{boxes:sec} shows reflected fillings are
fillings, the left segment is already forced, hence so is the right;
the unique edge $(A-1,A-1)$ at step $A-1$ reflects to the single edge
$(0,0)$ at step $A+1$, and the reflected left initial state is
$\mathrm{reflect}(2-(1)^w)=(1)^w$, the required final state).

Existence. Take the left segment $\sigma(k,0)$, $M(k,0,0)$, the central
chain and the single edge above, and the right segment
$\sigma(k-2,A-1)$, $M(k-2,A-1,0)$ for $A\le k-2<N$. All
parameters are legal, Lemma~\ref{boxes:rule} gives both segments'
masks, the endpoints are $(1)^w$ at both ends, and (D) holds at the
centre by the counts above. Hence a $B$ filling exists, and by the forcing it is unique; in particular the column $A+1$ state is $(1,2,\dots,2)$.
\end{proof}

\begin{corollary}[Pairings of the $B$ letter]\label{bletter:pair}
With $\mathcal L,\mathcal R,\mathrm{TH}$ as in Section~\ref{pair:sec},
$\mathcal L_B=\mathcal L_{\mathrm{rec}}(0^m)$,
$\mathcal R_B=\mathrm{mirror}(\mathcal L_B)$, and
$\mathrm{TH}_B=(w-1,0)$, where $m=\lfloor A/2\rfloor$; the $B$ letter graph is acyclic.
\end{corollary}

\begin{proof}
Any path joining two left ports lies in columns $\le A-1$: a step from columns $\le A-1$ to $\ge A$ must use the unique edge at step $A-1$, while a path joining two left ports would have to cross it twice.
Columns $\le A-1$ agree edge by edge with the $S(b^0)$ prefix graph
$G_{A-1}$, so by the recursion $\mathcal L$ of Section~\ref{pair:sec} (applied to
$b^0$, whose left key is $0^m$: the bits of $b^0$ at
$\{i<A-1:i\equiv A\}$ are all $0$),
$\mathcal L_B=\mathcal L_{\mathrm{rec}}(0^m)$. Repeatedly appending a
$0$ bit shifts the old free end and appends the new leftmost port, so
$\mathrm{free}(\mathcal L_B)=w-1$. By the reflection of
Theorem~\ref{bletter:unique}, right-segment components and
left-segment components are interchanged, the through path maps to
itself by uniqueness, hence
$\mathcal R_B=\mathrm{mirror}(\mathcal L_B)$ and
$\mathrm{free}(\mathcal R_B)=w-1-\mathrm{free}(\mathcal L_B)=0$; by
Section~\ref{setup:intro} (the unique through path has ends at the two free ports),
$\mathrm{TH}_B=(w-1,0)$. Acyclicity: steps $A-1$ and $A+1$ each carry
one edge, so no cycle crosses either cut; columns $\le A-1$ and
columns $\ge A+2$ are acyclic by the left induction of Section~\ref{pair:sec} and
reflection; the central chain runs from $(A+1,0)$ through
$(A,i),(A+1,i+1)$ ($i=0,\dots,A-2$) to $(A,A-1)$ without repetition and
uses all $2A-1$ edges, so it is acyclic.
\end{proof}

\section{Pairings}\label{pair:sec}

Fix $A\ge 2$, $N=2A-1$, $w=L_0=L_N=2\lfloor A/2\rfloor+1$ and $m=\lfloor A/2\rfloor=(w-1)/2$, with $L_k$, $t_k$, $n_k$, $j_{\max,k}$, $v_k$,
$\mathrm{lo}_k^*$, $\mathrm{hi}_k^*$ and $\sigma(k,S)$ as in Section~\ref{boxes:sec}.
We work under Theorem~\ref{boxes:G}: every filling of
the $S$ tile has state $\sigma(k,S_k)$ and mask $M(k,S_k,b_k)$ at step
$k$, where $S_k=\sum_{i<k}b_i$; the letter is then determined by its bit
string $b=(b_0,\dots,b_{N-1})$, of weight $A-1$, and is denoted $S(b)$.
The letter graph has vertices $(k,i)$, $0\le i<L_k$; interior columns
have degree $2$ and the two cut columns degree $1$, so components are
paths and cycles, and exactly one path joins the two cuts by the definition of a filling in Section~\ref{boxes:sec}; for $B$ this is Corollary~\ref{bletter:pair}. When acyclic we write $\mathcal L(S)$ ($\mathcal L(S(b))=L(b)$ in the notation of Section~\ref{setup:intro}) for the pairing of the left ports
$0,\dots,w-1$ by paths with both ends in column $0$, $\mathcal R(S)$
for the pairing of the right ports by paths with both ends in column
$N$, $\mathrm{TH}(S)$ for the through pair, and $\mathrm{free}$ for the
unique unmatched port of a pairing. Recall the recursion of Section~\ref{setup:intro}:
$\mathcal L_{\mathrm{rec}}$ starts with the single free port $f=0$ on ports $0..2i$ after round $i$; round $i$ ($1\le i\le m$) shifts every old pair by $+1$ and adjoins the pair $\{f+1,x_i\}$ where $x_i=2i$ if the round bit $c_i$ is $1$ and $x_i=0$ if $c_i=0$, updating $f=2i-x_i$. The free port is always an end port ($0$ or $2i$). Put
$\mathrm{lp}=\{i<A-1:i\equiv A\pmod 2\}=\{i_1<\dots<i_m\}$ and
$\mathrm{rp}=\{i:A-1\le i\le N-1,\ i\equiv A\pmod 2\}
=\{i'_1<\dots<i'_m\}$; both have $m$ elements by parity counting in
$[0,A-1)$ and $[A-1,2A-1)$, and $\mathrm{key}_L(b)$,
$\mathrm{key}_R(b)$ are the corresponding bit sublists. The mirror of a
pairing is $\{x,y\}\mapsto\{w-1-x,w-1-y\}$. Anomaly positions are
$a_k=a_k(S_k)$ and $a'=a_{k+1}$ at parameter $S_{k+1}=S_k+b_k$. The
left half uses regimes R1a, R1b, R2 of Section~\ref{boxes:sec}.
Write $\mathrm{lo}=\mathrm{lo}^*_k$, $\mathrm{hi}=\mathrm{hi}^*_k$ throughout this section. R1b ($k<A-1$, $k+A$ odd): $L_k=A$, $L_{k+1}=A+1$, $t_k=1$, $v_k=2$, $v_{k+1}=0$, $\mathrm{lo}'=\mathrm{lo}$, $\mathrm{hi}'=\mathrm{hi}+1$,
$n'=n+1$, $j_{\max}'=j_{\max}+1$, $a'=a+1-b$;
R1a ($k<A-1$, $k+A$ even): $L_k=A+1$, $L_{k+1}=A$, $t_k=0$, $v_k=0$,
$v_{k+1}=2$, $\mathrm{lo}'=\mathrm{lo}-1$, $\mathrm{hi}'=\mathrm{hi}$,
$n'=n+1$, $j_{\max}'=j_{\max}+1$, $a'=a-b$.
The rule mask $M(k,S,b)$ is used only through its row edges
(Lemma~\ref{boxes:rule}): row $i$ with $\sigma_i=2$ has no edge; with
$\sigma_i=0$ both edges $(i,i+t-1),(i,i+t)$; row $a$ has edge $a+t$ if
$b\ne (k+A)\bmod 2$ and $a+t-1$ otherwise; row $i$ with $\sigma_i=1$
outside the block has edge $i+t$ for $i<\mathrm{lo}$, $t=0$, and edge
$i+t-1$ for $i\ge\mathrm{hi}$, $t=1$. Its target indegrees are
$\sigma(k+1,S+b)$ (D).

\subsection{Reduction at the central cut}

\begin{lemma}[Central cut]\label{pair:cut}
Step $A-1$ of every $S$ letter has exactly one edge. Every cycle of the
letter graph lies in columns $\le A-1$, hence in the prefix graph
$G_{A-1}$, or in columns $\ge A$, hence in the suffix graph $H_A$,
where $G_k$ is the graph on columns $0..k$ with steps $0..k-1$ and
$H_k$ that on columns $k..N$ with steps $k..N-1$.
\end{lemma}
\begin{proof}
Step $A-1$ is regime R2: column $A-1$ has block $[0,A)$ of value
$v_{A-1}=2$ (as $2A-1$ is odd) except the anomaly $a_{A-1}$ of value
$1$. Row $i$ has out-degree $2-\sigma_i$, so only row $a_{A-1}$ is
active, with one edge; the edge set is the single edge
$e^*=(a_{A-1},a_{A-1}-b_{A-1})$ since $t_{A-1}=0$ by \eqref{boxes:L}
($L_{A-1}=L_A=A$). Deleting $e^*$ disconnects columns $\{0,\dots,A-1\}$
from $\{A,\dots,N\}$: every edge joins adjacent columns and step $A-1$
is the only step crossing the cut. A cycle $C$ is connected. If
$e^*\notin C$ then $C$ lies in the disconnected graph (letter graph minus $e^*$) on one
side. If $e^*\in C$ then $C-e^*$ is a path in $G-e^*$ joining the two
ends of $e^*$, on opposite sides, impossible. Hence $C$ lies on one
side; on the left its edges have steps $\le A-2$, that is, it lies in
$G_{A-1}$, and on the right in $H_A$.
\end{proof}

It therefore suffices to prove acyclicity of the left prefixes and,
by mirror transport, of the right suffixes; no induction along the
right half as a prefix is needed.

For the prefix graph $G_k$ and a vertex $(k,i)$ with $z_k(i)=1$, the
partner $p_k(i)$ is the row of the other endpoint of its path, provided that endpoint lies in column $0$. At $k=0$ every point is a path of length $0$ ($z_0\equiv1$) and $p_0(i)=i$ by convention; $\mathrm{closed}_0$ is
empty. For $k>0$, $\mathrm{closed}_k$ is the set of row pairs of paths
with both ends in column $0$, and an FF bridge is a path of positive
length with both ends in column $k$. Isolated points of $G_k$ (for
$k\ge1$ exactly the last-column rows with $z_k(i)=0$) form a separate
class: they carry no partner and no closed pair, and are the only
components besides paths described below. At $k=0$ there is no FF
bridge by the convention $p_0(i)=i$.

\subsection{The left induction}

\begin{proposition}[Left induction]\label{pair:left}
For every bit prefix and every $k\le A-1$, $G_k$ has no cycle and no FF
bridge (N2). The following properties also hold:
\begin{itemize}
\item[(N1)] $p_k$ is strictly increasing on rows with $z_k=1$ (hence
injective);
\item[(W-lo)] $i<\mathrm{lo}^*_k$ and $z_k(i)=1$ imply $p_k(i)=i$;
\item[(W-hi-s)] $i\ge\mathrm{hi}^*_k$ implies $z_k(i)=1$ and
$p_k(i)-i\in\{0,1\}$ if $v_k=2$, $p_k(i)-i\in\{-1,0\}$ if $v_k=0$;
in particular the offset lies in $\{-1,0,1\}$;
\item[(W-a)] the anomaly row $a_k$ has a (unique) column-$0$ partner,
different from the partners of all $z_k=1$ rows outside the block.
\end{itemize}
\end{proposition}

\begin{proof}
Base $k=0$: $\sigma(0,0)=(1)^w$, $n_0=1$, $\mathrm{lo}^*_0=m$,
$\mathrm{hi}^*_0=m+1$, $a_0=m$; $G_0$ has no edges, no closed pair, no FF
bridge, $p_0(i)=i$. (N1) is clear, (W-lo) is $p_0(i)=i$ for $i<m$,
(W-hi-s) has offset $0$ for $i\ge m+1$ in both parities, and (W-a) is
$p_0(m)=m$, distinct from the outside partners $p_0(i)=i$, $i\ne m$.

Step R1b ($k<A-1$, $k+A$ odd, $t_k=1$). The source block has value $2$
except $a$; there is no row of out-degree $2$. Row edges: $i<\mathrm{lo}$ gives $(i,i)$ through the lower edge ($t=1$); row $a$ gives $(a,a+1-b)=(a,a')$; block rows $i\ne a$
give nothing; $i\ge\mathrm{hi}$ gives $(i,i+1)$. Hence each target has
a unique possible source: $j<\mathrm{lo}'=\mathrm{lo}$ only from
$i=j$; $\mathrm{lo}\le j\le\mathrm{hi}$, the new block
$[\mathrm{lo}',\mathrm{hi}')=[\mathrm{lo},\mathrm{hi}+1)$, only from
$a$, landing at $j=a'$; $j\ge\mathrm{hi}+1$ only from $i=j-1$. Every
new $z'=1$ target therefore extends exactly one old path end by one
edge, with end row $\mathrm{end}(j)$ equal to $j$ in the lo region, $a$
at $a'$, and $j-1$ in the hi region. There is no double edge and no
shared target (indegrees are at most $1$). Rows with $z_k(i)=2$ are
already interior points of degree $2$ in $G_k$ and receive no edge in
this step, so they cannot become new ends. For $k\ge1$ the last-column
path ends of $G_k$ are exactly the $z_k=1$ rows, whose other ends lie
in column $0$ by the no-FF-bridge assertion; for $k=0$ the length-$0$ paths do the same. Each
path is extended by its unique outgoing edge; closed components are
unchanged. New $z'=0$ points are isolated and new $z'=1$ points, including $a'$ whose unique source is the old $a$ row, are leaves. Hence no new cycle: a cycle using a new edge would contain a leaf, impossible. Any path with a new $z'=1$ end still has its other end in column $0$. Thus
$p_{k+1}(j)=p_k(\mathrm{end}(j))$ and
$\mathrm{closed}_{k+1}=\mathrm{closed}_k$. (N1): $\mathrm{end}(j)$ is
strictly increasing in $j$ (lo region $j$; at $a'$ the value $a$, with
the largest lo-region end $\mathrm{lo}-1<a$ and the smallest hi-region
end $\mathrm{hi}>a$), so the induction hypothesis gives strict increase.
(W-lo): $j<\mathrm{lo}$ gives $p_{k+1}(j)=p_k(j)=j$. (W-hi-s): the new
column has $v'=0$; for $j\ge\mathrm{hi}+1$ the offset is
$p_k(j-1)-j=(p_k(j-1)-(j-1))-1$, and the bracket lies in $\{0,1\}$ by
the hypothesis at $v_k=2$, so the new offset lies in $\{-1,0\}$.
(W-a): the source is constantly the old $a$ row, so
$p_{k+1}(a')=p_k(a)$. No new closed pair arises in an R1b step.

Step R1a ($k<A-1$, $k+A$ even, $t_k=0$): two-path decomposition. The
source block has value $0$ except $a$. Row edges: $i<\mathrm{lo}$ gives
$(i,i)$; block rows $i\ne a$ give $(i,i-1),(i,i)$; row $a$ gives
$(a,a-1+b_k)$; $i\ge\mathrm{hi}$ gives $(i,i-1)$. The new block is
$[\mathrm{lo}',\mathrm{hi}')=[\mathrm{lo}-1,\mathrm{hi})$ with $v'=2$
and anomaly $a'=a-b_k$. Possible sources of a target $j$ are only the
rows $j$ and $j+1$. Outside uniqueness: $j<\mathrm{lo}-1$ comes only
from $i=j$ (row $j+1\le\mathrm{lo}-1<\mathrm{lo}$ has its edge to
$j+1$, and block rows $\ge\mathrm{lo}$ land at $\ge\mathrm{lo}-1>j$);
$j\ge\mathrm{hi}$ comes only from $i=j+1$ (rows $\ge\mathrm{hi}$ have
their edge to $j-1$). Inside the block the indegrees are $2$ except
$a'$, which has indegree $1$. The block subgraph (old rows
$\mathrm{lo}-1..\mathrm{hi}$, new targets $[\mathrm{lo}',\mathrm{hi})$,
edges restricted to them) is the disjoint union of two paths:
\begin{itemize}
\item $b_k=0$ ($a'=a$). Path A (carrying $a'$):
$(k,\mathrm{hi})-(k+1,\mathrm{hi}-1)-(k,\mathrm{hi}-1)-\cdots-
(k+1,a+1)-(k,a+1)-(k+1,a)=a'$, using edges
$((j,j-1),\,a+1\le j\le\mathrm{hi})$ and
$((j,j),\,a+1\le j\le\mathrm{hi}-1)$. Path B (the closing chain):
$(k,\mathrm{lo}-1)-(k+1,\mathrm{lo}-1)-(k,\mathrm{lo})-\cdots-
(k,a-1)-(k+1,a-1)-(k,a)$, then the left half-path of $(k,a)$ in $G_k$,
using $((\mathrm{lo}-1,\mathrm{lo}-1))$,
$((j,j-1)$ and $(j,j)$ for $\mathrm{lo}\le j\le a-1)$, and the row-$a$
edge $(a,a-1)$.
\item $b_k=1$ ($a'=a-1$). Path A$'$ (carrying $a'$):
$(k,\mathrm{lo}-1)-(k+1,\mathrm{lo}-1)-(k,\mathrm{lo})-\cdots-
(k,a-1)-(k+1,a-1)=a'$, using $((\mathrm{lo}-1,\mathrm{lo}-1))$ and
$((j,j-1)$ and $(j,j)$ for $\mathrm{lo}\le j\le a-1)$. Path B$'$ (the
closing chain): $(k,\mathrm{hi})-(k+1,\mathrm{hi}-1)-\cdots-
(k,a+1)-(k+1,a)-(k,a)$, then the left half-path of $(k,a)$ in $G_k$,
using $((j,j-1),\,a+1\le j\le\mathrm{hi})$,
$((j,j),\,a+1\le j\le\mathrm{hi}-1)$, and the row-$a$ edge $(a,a)$.
\end{itemize}
Verification: for $b_k=0$ path A uses old rows $\{a+1..\mathrm{hi}\}$
and new targets $\{a..\mathrm{hi}-1\}$, path B old rows
$\{\mathrm{lo}-1..a\}$ and new targets $\{\mathrm{lo}-1..a-1\}$; for
$b_k=1$ path A$'$ uses old rows $\{\mathrm{lo}-1..a-1\}$ and new
targets $\{\mathrm{lo}-1..a-1\}$, path B$'$ old rows
$\{a..\mathrm{hi}\}$ and new targets $\{a..\mathrm{hi}-1\}$. The two
paths are vertex-disjoint, every listed edge is a rule edge, and every
block row and target occurs exactly as often as its degree dictates
(block targets $\ne a'$ have indegree $2$, $a'$ has indegree $1$).
Empty ranges are skipped: for instance if $a=\mathrm{hi}-1$ and
$b_k=0$, path A is the single edge $((\mathrm{hi},\mathrm{hi}-1))$; if
$a=\mathrm{lo}$ and $b_k=1$, path A$'$ is the single edge
$((\mathrm{lo}-1,\mathrm{lo}-1))$. Degrees in $G_{k+1}$: a new target
$(k+1,j)$ has degree $z'(j)$ (only incoming edges), $2$ inside the
block except $a'$ with degree $1$; an old row $(k,i)$, $k\ge1$, has
degree $z_k(i)+(2-z_k(i))=2$ (incoming edges counted in $G_k$ plus
outgoing edges here); a block row with $z_k(i)=0$ is isolated in $G_k$
and has degree $2$ in $G_{k+1}$, an interior point of a path. The end
rows $(k,\mathrm{hi})$, $(k,\mathrm{lo}-1)$ of paths A/A$'$ and
$(k,a)$ have degree $1$ inside the block subgraph and degree $2$ in
$G_{k+1}$, each joined to a left half-path of $G_k$; the only block
point of degree $1$ in $G_{k+1}$ is $a'$. Attachment rows (old $z=1$
rows adjacent to the new column): for $b_k=0$, $\mathrm{hi}$ (path A)
and $\mathrm{lo}-1,a$ (the two ends of path B); for $b_k=1$,
$\mathrm{lo}-1$ (path A$'$) and $\mathrm{hi},a$ (the two ends of path
B$'$). At $k=0$ there is no $z=0$ row ($n_0=1$, $\mathrm{lo}=a=m$,
$\mathrm{hi}=m+1$), $G_0$ has no edges, and the same two paths read
$(0,\mathrm{hi})-(1,\mathrm{hi}-1)$, $(0,\mathrm{lo}-1)-(1,\mathrm{lo}-1)-(0,a)$
for $b=0$ and $(0,\mathrm{lo}-1)-(1,\mathrm{lo}-1)$,
$(0,\mathrm{hi})-(1,\mathrm{hi}-1)-(0,a)$ for $b=1$, with the
$p_0(i)=i$ convention.

Consequences. A lo-region or hi-region new target extends the
component of its unique source row ($\mathrm{end}(j)=j$ in the lo
region, $\mathrm{end}(j)=j+1$ in the hi region), so
$p_{k+1}(j)=p_k(\mathrm{end}(j))$. Path A/A$'$ joins the attachment
row's half-path to the new end $a'$:
$p_{k+1}(a')=p_k(\mathrm{hi})$ if $b_k=0$ and
$p_{k+1}(a')=p_k(\mathrm{lo}-1)$ if $b_k=1$. Path B/B$'$ joins two old paths from column $0$ to column $k$ (LF half-paths) into one path with both ends in column $0$. One attachment row is $a$; the other is $\mathrm{lo}-1$ or $\mathrm{hi}$. Both have $z=1$ and are distinct, since $0\le\mathrm{lo}-1<a<\mathrm{hi}\le A<L_k$. Here $(k,a)$ has $z_k(a)=1$ by definition of anomaly, so its other end is in column $0$ by (N1)/convention. By injectivity in (N1) their partners are distinct, so the two half-paths lie in different components and merge without forming a cycle. Exactly one new closed pair
$\{p_k(a),p_k(\mathrm{lo}-1)\}$ ($b_k=0$) or
$\{p_k(a),p_k(\mathrm{hi})\}$ ($b_k=1$) is created. No other merger
occurs: outside targets have indegree $1$ with unique source, and
every block edge belongs to path A/A$'$ or B/B$'$. In particular the
two (a)-type double-edge rows are the block $z=0$ rows, isolated in
$G_k$ and interior points of paths A/A$'$/B/B$'$, producing no FF
bridge; and a block target with indegree $2$ receives exactly its two
source rows $j,j+1$, which meet the same target only when the two
attachment rows are adjacent (the chain-end case), otherwise the joins
pass through old $z=0$ rows: after contracting the chain interior,
only the B/B$'$ attachments join two old LF paths, creating exactly
one closed pair. Every component of $G_{k+1}$ is an old closed pair,
or still contains a column-$0$ end after extension or merger (the
$a'$ component through path A/A$'$ and its attachment row; the B/B$'$
component has both ends in column $0$); hence no FF bridge and no
cycle, since extensions add leaves and the only possible cycle-forming
merger, B/B$'$ self-joining, is excluded by distinct partners.

Source of $a'$ (sharp form). R1b: the unique source is always the old
$a$ row. R1a, $b_k=0$: the source is row $a+1$ if $a<\mathrm{hi}-1$ (a
block $z=0$ row) or row $\mathrm{hi}$ if $a=\mathrm{hi}-1$ (a hi-outside
row); the partner is inherited along path A,
$p_{k+1}(a')=p_k(\mathrm{hi})$; the chain carries $\mathrm{hi}-1-a$
block $z=0$ rows and its length is unbounded in general (at step
$k=A-2$ with all earlier bits $1$ and current bit $0$ one has
$a=\mathrm{lo}$ and $\mathrm{hi}-1-a=k$; at $A=2$, $k=0$, the chain is
empty). R1a, $b_k=1$: the source is row $a-1$ if $a>\mathrm{lo}$ (a
block $z=0$ row) or row $\mathrm{lo}-1$ if $a=\mathrm{lo}$ (a lo-outside
row); $p_{k+1}(a')=p_k(\mathrm{lo}-1)$ along path A$'$. The old $a$ row
is never a source of $a'$ in R1a (for $b_k=0$ it goes to $a-1\ne a'$;
for $b_k=1$ to $a\ne a'=a-1$). For example at $A=3$,
$b=(1,0,1,0,0)$, step $k=1$: $\sigma_1=(1,1,0,1)$, $a_1=1$,
$\mathrm{lo}=1$, $\mathrm{hi}=3$, and $a'=1$ has unique source row $2$,
a block $z=0$ row, reaching column $0$ along path A through the
attachment row $\mathrm{hi}=3$.

Maintenance at $k+1$ in the R1a step. (N1): in the lo region partners
are $j\le\mathrm{lo}-2$; at $a'$ the partner is $p_k(\mathrm{hi})>
p_k(\mathrm{lo}-1)=\mathrm{lo}-1$ if $b_k=0$, or $p_k(\mathrm{lo}-1)=
\mathrm{lo}-1$ if $b_k=1$; in the hi region partners are $p_k(j+1)$,
strictly increasing, with smallest value $p_k(\mathrm{hi}+1)>
p_k(\mathrm{hi})$ ($b_k=0$) or $>\mathrm{lo}-1$ ($b_k=1$) when the
region is nonempty; comparisons involving an empty hi region are
vacuous. (W-lo): $j<\mathrm{lo}'=\mathrm{lo}-1$ has source $j<\mathrm{lo}$,
so $p_{k+1}(j)=p_k(j)=j$. (W-hi-s): the new column has $v'=2$; for
$j\ge\mathrm{hi}'=\mathrm{hi}$ the offset is
$p_{k+1}(j)-j=p_k(j+1)-j=(p_k(j+1)-(j+1))+1$, and the bracket lies in
$\{-1,0\}$ by the hypothesis at $v_k=0$, so the new offset lies in
$\{0,1\}$. (W-a): existence and formula are from the source
classification; distinctness from outside partners follows from
injectivity in (N1) (a repeated partner would put three ends on one
component, or $a'$ and an outside row on one component, an FF bridge,
excluded above). Finally
$\mathrm{closed}_{k+1}=\mathrm{closed}_k$ plus the single B/B$'$ pair.
This completes the induction through $k<A-1$.

Step R2 ($k=A-1$ to column $A$), for completeness: the mask is the
single edge $((a,a-b_{A-1}))$; $G_A$ is $G_{A-1}$ plus one leaf edge,
with no cycle and no new closed pair. The proposition asserts acyclicity
only up to $G_{A-1}$, which is what Lemma~\ref{pair:cut} requires.
\end{proof}

The lp steps are the R1a steps $k<A-1$ with $k\equiv A\pmod 2$; in
order $k_1<\dots<k_m$, where $A=2m$ gives $k_r=2r-2$ and $A=2m+1$ gives
$k_r=2r-1$. The staging columns are $s_r=k_r+1$ ($s_0=0$), and
$s_m=A-1$ in both parities. Between $s_{r-1}$ and $k_r$ the steps in $[s_{r-1},k_r)$ are R1b steps only (possibly empty); in all cases
$\mathrm{closed}_{k_r}=\mathrm{closed}_{s_{r-1}}$ since R1b steps add
no closed pair.

\begin{lemma}[Window pinning]\label{pair:pin}
At the $r$-th lp step $k=k_r$, with column parameters
$(\mathrm{lo},\mathrm{hi},a)$: $\mathrm{lo}=m-r+1$;
$\mathrm{hi}=m+r$ if $A$ even, $\mathrm{hi}=m+r+1$ if $A$ odd;
$p_k(\mathrm{lo}-1)=m-r$; $p_k(\mathrm{hi})=m+r$; and $p_k(a)=\varphi_r$, where $\varphi_r=\varphi'+1+(m-r)$ is the free port of the first $r-1$ recursion rounds shifted (see Theorem~\ref{pair:staging}; $\varphi_1=m$).
\end{lemma}
\begin{proof}
Parameters: $A=2m$, $k=2r-2$: $n_k=2r-1$, $L_k=2m+1$,
$\mathrm{lo}=(2m+1-(2r-1))/2=m-r+1$, $\mathrm{hi}=m+r$.
$A=2m+1$, $k=2r-1$: $n_k=2r$, $L_k=2m+2$, $\mathrm{lo}=m-r+1$,
$\mathrm{hi}=m+r+1$. (W-lo) gives $p_k(\mathrm{lo}-1)=\mathrm{lo}-1=m-r$.
The number of $z=1$ rows at column $k$ is $L_k-(n_k-1)=2m-2r+3$ in both
parities (directly: $(2m+1)-(2r-2)$ for $A$ even, $(2m+2)-(2r-1)$ for
$A$ odd), which equals the number of free ports
$(2m+1)-2(r-1)$ not used by the $r-1$ closed pairs. By the induction hypothesis the partner map is injective; at $k=0$ it is the identity. Hence distinct $z=1$ ends have distinct column-$0$ partners, and (N1) makes this bijection
strictly increasing, hence an equality of ordered lists. The hi region
has $L_k-\mathrm{hi}=m-r+1$ rows in both parities, so its partners are
the largest $m-r+1$ free ports $\{m+r,\dots,2m\}$ and in particular
$p_k(\mathrm{hi})=m+r$. Below $m+r$ the unoccupied-by-closed free ports
not taken by the lo region form the single port $\varphi_r$, the stage
$r-1$ free port shifted into the window $[m-r+1,m+r-1]$; by (N1)
$p_k(\mathrm{lo}^*_k-1)=m-r$ (as ports), while $a$ is a row index; strict increase is in the row order, and $p_k(\mathrm{lo}^*_k-1)=m-r<p_k(a)<p_k(\mathrm{hi}^*_k)=m+r$, so $p_k(a)=\varphi_r$.
\end{proof}

\begin{lemma}[lp chain]\label{pair:chain}
At an lp step, path B (resp.\ B$'$) of the R1a decomposition is the
unique maximal alternating chain joining two old LF half-paths. Its
interior points are the new-column $z'=2$ targets and the old-column
block $z=0$ rows, each of degree $2$ in $G_{k+1}$; its end attachment
rows are the old $a$ row and $\mathrm{lo}-1$ if $b_k=0$, $\mathrm{hi}$
if $b_k=1$. It creates exactly one closed pair:
$\{\varphi_r,m-r\}$ if $b_k=0$ and $\{\varphi_r,m+r\}$ if $b_k=1$.
The new anomaly $a'$ lies on path A/A$'$ and takes no part in the
closure.
\end{lemma}
\begin{proof}
Interior degree and unique sources are those of the two-path
decomposition: a new target $j$ has sources $\{j,j+1\}$ and the chain
uses both edges; a $z=0$ row has its two outgoing edges in the step.
No interior point is a column-$0$ or column-$k$ end, so the chain has
no free end inside the block; its two attachments are $z=1$ rows with
distinct partners by (N1), giving one closed pair with ports from Lemma~\ref{pair:pin}. Here the old $a$ row has $z_k(a)=1$ by the anomaly definition, so its half-path ends in column $0$. We check both parities. For $A$ even, $k_r=2r-2$; the
preceding step $k_r-1$ ($r\ge2$) is R1b and changes no closed pair;
at the lp step $(\mathrm{lo},\mathrm{hi})=(m-r+1,m+r)$, $L_k=2m+1$; for
$r=1$, $k_1=0$, $(\mathrm{lo},\mathrm{hi})=(m,m+1)$, $a=m$, and path B
is $(0,m-1)-(1,m-1)-(0,m)$, path B$'$ is $(0,m+1)-(1,m)-(0,m)$, each
with one new-column interior point, neither containing $a'$. For $A$
odd, $k_r=2r-1$; the preceding step $k_r-1=2r-2$ is R1b (step $0$ when
$r=1$); at the lp step $(\mathrm{lo},\mathrm{hi})=(m-r+1,m+r+1)$,
$L_k=2m+2$. The entering edge on the $a$ side is $(a,a-1)$ if $b_k=0$
and $(a,a)$ if $b_k=1$ in both parities, verbatim; only the attachment
row number $\mathrm{hi}$ differs by $1$, while the port $m+r$ is the
same, pinned by counting in Lemma~\ref{pair:pin} rather than by row
number. Non-lp steps are R1b steps with $\mathrm{closed}$ unchanged.
\end{proof}

\begin{theorem}[Staging]\label{pair:staging}
For $0\le r\le m$, at staging column $s_r$ the set
$\mathrm{closed}_{s_r}$ equals the pair set of
$\mathcal L_{\mathrm{rec}}(\mathrm{key}_1\dots\mathrm{key}_r)$ shifted
by $+(m-r)$ in port coordinates, where $\mathrm{key}_j=b_{k_j}$ for $1\le j\le r$.
In particular $\mathrm{closed}_{A-1}=\mathcal L_{\mathrm{rec}}
(\mathrm{key}_L)$ (shift $0$ at $r=m$).
\end{theorem}
\begin{proof}
Induction on $r$; $r=0$ is $\mathrm{closed}_0=\emptyset$. The steps in
$[s_{r-1},s_r)$ are: for $A$ even, $r\ge2$, the R1b step $2r-3$ and the
lp step $k_r=2r-2$; for $A$ even, $r=1$, the single lp step $k_1=0$; for
$A$ odd, the R1b step $2r-2$ and the lp step $k_r=2r-1$. Closed
components are never modified later (their interior points have degree
$2$ already), and R1b steps add nothing, so
$\mathrm{closed}_{s_r}=\mathrm{closed}_{s_{r-1}}$ plus the pair of
Lemma~\ref{pair:chain}. To compare this pair with the recursion, write
$\varphi'$ for the free port before round $r$ in port coordinates
$0..2r-2$, so $\varphi_r=\varphi'+1+(m-r)$. If the bit is $0$, the new
pair is $\{\varphi_r,m-r\}$; the recursion adds $\{0,\varphi'+1\}$ and
shifting by $+(m-r)$ gives $\{m-r,\varphi'+1+(m-r)\}
=\{m-r,\varphi_r\}$, and old pairs shift by $+1$ then $+(m-r)$, i.e.\
by $+(m-r+1)$ in total, matching the induction hypothesis. If the bit
is $1$, the new pair is $\{\varphi_r,m+r\}$; the recursion adds
$\{2r,\varphi'+1\}$, shifted $\{m+r,\varphi_r\}$, and old pairs match
as before. This proves the induction step.
\end{proof}

\begin{corollary}[Left pairing]\label{pair:leftcor}
$\mathcal L(S(b))=\mathcal L_{\mathrm{rec}}(\mathrm{key}_L(b))$; it
depends only on $\mathrm{key}_L(b)$, and
$\mathrm{free}(\mathcal L)=p_{A-1}(a_{A-1})$.
\end{corollary}
\begin{proof}
A path with both ends in column $0$ cannot use the single central edge
$e^*$ (that would cross it twice), so it lies in columns $\le A-1$ and
is a closed component of $G_{A-1}$; conversely every closed component
of $G_{A-1}$ is complete (interior degree $2$, no further edge can be
added). Hence $\mathcal L(S(b))=\mathrm{closed}_{A-1}$, and
Theorem~\ref{pair:staging} at $r=m$ gives the recursion value. At
column $A-1$ the only $z=1$ row is $a_{A-1}$; the $w=2m$ closed ports
plus this one port exhaust all ports, so
$\mathrm{free}(\mathcal L)=p_{A-1}(a_{A-1})$. Non-lp steps add no
closed pair (Proposition~\ref{pair:left}).
\end{proof}

\subsection{Mirror transport and the right half}

Define the reflection of a row $i$ in column $k$ by
$i^r=L_k-1-i$. For a mask sequence $M=(M_k)$ let $\mathrm{rev}(M)$ have
$k'$-step, $k'=N-1-k$,
\[
 \mathrm{rev}(M)_{k'}=\{(L_{k+1}-1-j,\,L_k-1-i):(i,j)\in M_k\}.
\]
For an edge $(i,j)\in M_k$ put $(i',j')=(L_{k+1}-1-j,\,L_k-1-i)$ in step $k'=N-1-k$. Then out-degree of $i'$ in the image equals indegree of $j$ in $M_k$, and indegree of $j'$ equals outdegree of $i$. Hence $\mathrm{rev}$ reverses out/in degrees and is an involution. If $M$ is a filling with states $z_k$, then $\mathrm{rev}(M)$ is a filling with states $z^r_{k'}(i)=2-z_{N-k'}(L_{N-k'}-1-i)$ (out-degree relation).

\begin{lemma}[Column symmetry]\label{pair:sym} (same content as Lemma~\ref{boxes:sym}; restated here for the transport below)
For all columns $j$: $L_{N-j}=L_j$; $n_{N-j}=n_j$ and
$\mathrm{lo}_{N-j}^*=\mathrm{lo}_j^*$ (hence
$\mathrm{hi}_{N-j}^*=\mathrm{hi}_j^*$); $v_{N-j}=2-v_j$.
\end{lemma}
\begin{proof}
$N=2A-1$ is odd. If $k<A$ and $k\equiv A\pmod 2$ then $N-k>A$ and
$N-k\equiv A-1\not\equiv A\pmod 2$, so the right branch of \eqref{boxes:L} gives
$L_{N-k}=A+1=L_k$. If $k<A-1$ and $k\not\equiv A\pmod 2$ then $N-k>A$
and $N-k\equiv A\pmod 2$, giving $L_{N-k}=A=L_k$. Columns $A-1,A$
interchange, both of height $A$. If $k>A$ and $k\not\equiv A\pmod 2$
then $N-k<A$ and $N-k\equiv A\pmod 2$, so $L_{N-k}=A+1=L_k$; if $k>A$
and $k\equiv A\pmod 2$ then $N-k<A$ and $N-k\not\equiv A$, so
$L_{N-k}=A=L_k$. Also
$n_{N-j}=\min(N-j+1,A,2A-(N-j))=\min(2A-j,A,j+1)=n_j$ (the three
arguments are permuted), $\mathrm{lo}^*=(L_j-n_j)/2$ inherits the
equality, and $(N-j)+A\equiv(j+A)+1\pmod 2$ gives $v_{N-j}=2-v_j$
(including $n_j=1$ at the ends; $(v_0,v_N)=(0,2)$ for $A$ even and
$(2,0)$ for $A$ odd).
\end{proof}

\begin{lemma}[Regime mirror pairs]\label{pair:regimes}
The mirror step $k'=N-1-k$ pairs regimes only as
$(\mathrm{R1a},\mathrm{R4b})$, $(\mathrm{R1b},\mathrm{R4a})$,
$\{\mathrm{R1a},\mathrm{R3}\}$ (at $\{k,k'\}=\{A-2,A\}$), and
$(\mathrm{R2},\mathrm{R2})$ (at $k=A-1$).
\end{lemma}
\begin{proof}
For $k<A-1$ (so $k'\ge A$): $(k')+A=3A-2-k\equiv A-k\equiv k+A\pmod 2$.
If $k+A$ is even, $\mathrm{reg}(k)=\mathrm{R1a}$; for $k<A-2$ one has
$k'>A$ and $\mathrm{reg}(k')=\mathrm{R4b}$, while $k=A-2$ gives $k'=A$
and $\mathrm{reg}(k')=\mathrm{R3}$ (note $k=A-2$ has $k+A=2A-2$ even,
so R1b is excluded there). If $k+A$ is odd, $\mathrm{reg}(k)=\mathrm{R1b}$ and $k<A-2$,
so $\mathrm{reg}(k')=\mathrm{R4a}$. The case $k=A-1$ is self-mirror
R2. For $k=A$: $k'=A-2$, $k+A=2A$ even, pair $(\mathrm{R3},
\mathrm{R1a})$. For $k>A$: $(k'+A)-(k+A)=N-1-2k=2A-2-2k$ is even, so
$k+A$ odd gives $(\mathrm{R4a},\mathrm{R1b})$ and even gives
$(\mathrm{R4b},\mathrm{R1a})$. In particular R2 is self-mirror, R3
pairs only with R1a, R1b only with R4a, R4b only with R1a, and the two
images of R1a split between R4b and R3 according as $k<A-2$ or
$k=A-2$.
\end{proof}

\begin{lemma}[State mirror]\label{pair:state}
With $S^r_k=(A-1)-(S_k+b_k)$ the prefix sum of $\mathrm{reverse}(b)$ before step $k'=N-1-k$,
$\mathrm{reflect}(2-\sigma(k+1,S+b))=\sigma(k',S^r)$ (S3) and
$\mathrm{reflect}(2-\sigma(k,S))=\sigma(k'+1,(A-1)-S)$ (S5).
\end{lemma}
\begin{proof}
By Lemma~\ref{pair:sym} column $k'$ has the same height, $n$ and
$\mathrm{lo}^*$ as column $k+1$, and $v_{k'}=2-v_{k+1}$. Reflection
sends the block $[\mathrm{lo}',\mathrm{hi}')$ to
$[L_{k+1}-\mathrm{hi}',L_{k+1}-\mathrm{lo}')=
[\mathrm{lo}_{k'}^*,\mathrm{hi}_{k'}^*)$ since
$\mathrm{lo}^*+\mathrm{hi}^*=L$ in both columns; block values become
$2-v_{k+1}=v_{k'}$, outside values $1$ stay $1$, and the anomaly
$a'$ maps to $L_{k+1}-1-a'$ with value $1$. It remains to check
$L_{k+1}-1-a'=a_{k'}(S^r)$, where
$a_k(S)=\mathrm{lo}_k^*+j_{\max,k}-S$ and $a'$ follows the regime
migration table of Section~\ref{boxes:sec}. Let $a^r$ denote the anomaly position in column $k'$ at parameter $S^r$. Then $a'+a^r=L_{k+1}-1$ in each of the seven ordered regime pairs (R1a,R4b), (R1a,R3), (R1b,R4a), (R3,R1a), (R2,R2), (R4a,R1b), (R4b,R1a). Class by class (with $\mathrm{lo}=\mathrm{lo}_k^*$):
$(\mathrm{R1a},\mathrm{R4b})$ or $(\mathrm{R1a},\mathrm{R3})$:
$2\mathrm{lo}+k=A$, $a'=\mathrm{lo}+k-S-b$,
$a^r=\mathrm{lo}-1+S+b$, sum $A-1=L_{k+1}-1$.
$(\mathrm{R1b},\mathrm{R4a})$: $a'=a+1-b$ with $a=\mathrm{lo}+k-S$, $a^r=\mathrm{lo}^*+S+b$ with $\mathrm{lo}^*=\mathrm{lo}$ by Lemma~\ref{pair:sym}; sum $2\mathrm{lo}+k+1=A=L_{k+1}-1$ since $2\mathrm{lo}+k+1=A$ in R1b.
$(\mathrm{R3},\mathrm{R1a})$ ($k=A$, $k'=A-2$):
$a'=a+1-b=(A-1-S)+1-b$, $a^r=\mathrm{lo}^*+(A-2)-((A-1)-(S+b))
=\mathrm{lo}^*+S+b-1$ with $\mathrm{lo}^*=1$; sum $A=L_{A+1}-1$.
$(\mathrm{R2},\mathrm{R2})$: $a'=a-b=A-1-S-b$, $a^r=S+b$; sum
$A-1=L_A-1$. $(\mathrm{R4a},\mathrm{R1b})$: $2\mathrm{lo}=k-A+1$,
$a'=\mathrm{lo}+A-1-S-b$, $a^r=\mathrm{lo}+k'-(A-1)+S+b$ with
$k'=2A-2-k$; sum $2\mathrm{lo}+k'=A-1=L_{k+1}-1$.
$(\mathrm{R4b},\mathrm{R1a})$: $2\mathrm{lo}=k-A$,
$a'=\mathrm{lo}+1+A-1-S-b$, $a^r=\mathrm{lo}+1+k'-(A-1)+S+b$; sum
$2\mathrm{lo}+k'+2=A=L_{k+1}-1$. This proves (S3); (S5) at $k\ge1$ is
(S3) at $k-1$ (the mirrored prefix sum is $(A-1)-S$ since the mirror
bit is still $b$), and at $k=0$ both ends are $(1)^w$.
\end{proof}

\begin{lemma}[Mask mirror]\label{pair:maskmirror}
$\mathrm{rev}(S(b))=S(\mathrm{reverse}(b))$ for every letter.
\end{lemma}
\begin{proof}
Fix step $k$, put $k'=N-1-k$ and $S^r=(A-1)-(S+b)$, where $S=S_k$.
(1) By Lemma~\ref{pair:state} the two end states of the mirrored step
are $\sigma(k',S^r)$ and $\sigma(k'+1,S^r+b)$ with the same bit $b$.
(2) The image $(r,s)=(L_{k+1}-1-j,L_k-1-i)$ of an edge $(i,j)$ is in
range: $s-r=j-i+L_k-L_{k+1}$, so rising steps ($j-i\in\{0,1\}$) become
$-1,0$, falling steps become $0,1$, and the equal-height R2 step stays
$-1,0$; the image edge is legal. By the bijective edge correspondence,
out-degree of $r$ is $\sigma(k+1,S+b)_j=2-\sigma(k',S^r)_r$ and
indegree of $s$ is $2-\sigma(k,S)_i=\sigma(k'+1,S^r+b)_s$. (3) Legal
masks between two given family states are unique
(Lemma~\ref{boxes:unique}), so the image is $M(k',S^r,b)$. Hence step
$k'$ of $\mathrm{rev}(S(b))$ has bit $b_k=\mathrm{reverse}(b)_{k'}$
and prefix sum $S^r$, that is,
$\mathrm{rev}(S(b))=S(\mathrm{reverse}(b))$.
\end{proof}

\begin{lemma}[Key mirror]\label{pair:key}
$\mathrm{key}_L(\mathrm{reverse}(b))
=\mathrm{reverse}(\mathrm{key}_R(b))$.
\end{lemma}
\begin{proof}
The map $i\mapsto N-1-i$ sends $\mathrm{rp}$ to $\mathrm{lp}$: for $i'\in\mathrm{rp}$, $i=N-1-i'$ satisfies $0\le i<A-1$ (since $i'>A-1$ as $i'=A-1$ is impossible, $A-1\not\equiv A$) and $i\equiv i'\equiv A\pmod2$; it is an involution, hence a bijection reversing order. The same
formula inverts it ($N$ odd). It reverses order:
$i_{m+1-r}=N-1-i'_r$ for the increasing enumerations. Therefore
$\mathrm{key}_L(\mathrm{reverse}(b))_s
=\mathrm{reverse}(b)_{i_s}=b_{N-1-i_s}=b_{i'_{m+1-s}}
=\mathrm{key}_R(b)_{m+1-s}$.
\end{proof}

For the suffix graph $H_k$ ($k\ge A$) define right-closed pairs (both
ends in column $N$), frontier bridges (one end in column $k$, one in
column $N$), LL bridges (both ends in column $k$), and isolated points
(column-$k$ points of degree $2-z_k(i)$ in $H_k$ for $k<N$; at $k=N$
the zero-length bridge convention gives partner equal to itself). The
right induction quantities are: (N1$'$) partners in column $N$ of the
$z_k=1$ rows of column $k$ are strictly increasing in the row; (N2$'$)
no LL bridge in $H_k$ for $k\ge A$, together with (W$'$) below; and
(N3$'$) right-closed pairs are only added as $k$ decreases. Put
$d_k=w-L_k$. (W$'$) asserts: (W$'$-hi) if $i\ge\mathrm{hi}^*_k$ and
$z_k(i)=1$, the column-$N$ partner of $(k,i)$ in $H_k$ is exactly
$i+d_k$; (W$'$-lo) if $i<\mathrm{lo}^*_k$ and $z_k(i)=1$, the partner lies
in $\{i+d_k-1,i+d_k,i+d_k+1\}$ and partners increase strictly with $i$
(that is (N1$'$)); (W$'$-a) the anomaly row $a_k$ has an unoccupied
right partner, distinct from all outside-row partners.

\begin{proposition}[Right transport]\label{pair:right}
Assume Proposition~\ref{pair:left} and Theorem~\ref{pair:staging} for
the left half. Then (N1$'$), (N2$'$), (N3$'$) and (W$'$) hold for every
$k\ge A$ and every letter; $H_A$ is acyclic; and
$\mathcal R(S(b))=\mathrm{mirror}(\mathcal L_{\mathrm{rec}}
(\mathrm{reverse}(\mathrm{key}_R(b))))$, depending only on
$\mathrm{key}_R(b)$.
\end{proposition}
\begin{proof}
Fix $b$ and $b^r=\mathrm{reverse}(b)$. By Lemma~\ref{pair:maskmirror},
$\mathrm{rev}$ is a graph isomorphism $(c,i)\mapsto(N-c,L_c-1-i)$ from
$S(b)$ to $S(b^r)$, sending $H_k(S(b))$ to $G_{N-k}(S(b^r))$. Component
types correspond: left-closed pairs to right-closed pairs,
column-$0$/column-$j$ bridges to column-$N$/column-$k$ frontier
bridges, FF bridges to LL bridges; for $k<N$ a left isolated point
($z_{N-k}(i^r)=0$) corresponds to a right isolated point, since its
degree in the prefix is $z_{N-k}(i^r)=2-z_k(i)$, zero exactly when
$z_k(i)=2$; at $k=N$ both sides use the zero-length convention. The
induction quantities transport item by item. (N1) to (N1$'$): under $(c,i)\mapsto(N-c,L_c-1-i)$, two distinct partners $x<y$ in column $0$ map to $w-1-y<w-1-x$ in column $N$; together with the reversal of source rows this preserves strict increase.
(N2) to (N2$'$): isomorphism preserves the absence of FF/LL bridges.
(W-lo) to (W$'$-hi): by Lemma~\ref{pair:sym},
$\mathrm{lo}_{N-k}^*=\mathrm{lo}_k^*$ and $L_{N-k}=L_k$; the hi-region
row $i\ge\mathrm{hi}^*_k$ of $S(b)$ maps to row $i^r=L_k-1-i<
\mathrm{lo}_{N-k}^*$ of $S(b^r)$, with $z=1$ preserved by the duality
in Lemma~\ref{pair:state}; (W-lo) gives partner $i^r$, transported to
$w-1-i^r=i+(w-L_k)=i+d_k$. (W-hi-s) to (W$'$-lo): partners within
$\{i^r-1,i^r,i^r+1\}$ in the mirror become partners within
$\{i+d_k-1,i+d_k,i+d_k+1\}$, and strict increase is preserved by the
double reversal. (W-a) to (W$'$-a): injectivity of partners is an
isomorphism invariant. Staging: mirrored staging columns $N-s_r$ carry right-closed sets $\mathrm{mirror}(\mathcal L_{\mathrm{rec}}(\mathrm{key}_1\dots\mathrm{key}_r)\text{ shifted by }+(m-r))$; we use only this conclusion form. The induction is transported by the isomorphism termwise; no separate rightward induction is needed. The base $k=N$ (no edges, zero-length bridges, identity order) mirrors $G_0$.

Acyclicity of $H_A$: a cycle in $H_A$ would mirror to a cycle in
$G_{N-A}(S(b^r))=G_{A-1}(S(b^r))$, excluded by
Proposition~\ref{pair:left}; with Lemma~\ref{pair:cut} the whole
letter graph is acyclic. The right pairing formula: under $\mathrm{rev}$,
$\mathcal R(S(b))$ maps to $\mathcal L(S(b^r))$ with every end mirrored,
i.e.\ $\mathcal L(S(b^r))=\mathrm{mirror}(\mathcal R(S(b)))$, hence
$\mathcal R(S(b))=\mathrm{mirror}(\mathcal L(S(b^r)))$ (mirror is an
involution). By Corollary~\ref{pair:leftcor},
$\mathcal L(S(b^r))=\mathcal L_{\mathrm{rec}}(\mathrm{key}_L(b^r))$,
and by Lemma~\ref{pair:key}
$\mathrm{key}_L(b^r)=\mathrm{reverse}(\mathrm{key}_R(b))$. Thus
$\mathcal R=\mathrm{mirror}(\mathcal L\circ\mathrm{reverse})$, that
is, $\mathcal R(S(b))=\mathrm{mirror}(\mathcal L_{\mathrm{rec}}
(\mathrm{reverse}(\mathrm{key}_R(b))))$, depending only on
$\mathrm{key}_R(b)$. The through path is preserved by $\mathrm{rev}$,
so its ends are $\mathrm{free}(\mathcal L)$ and
$\mathrm{free}(\mathcal R)$, as in Section~\ref{setup:intro}.
\end{proof}

\begin{corollary}[Injectivity of the recursion]\label{pair:inj}
$\mathcal L_{\mathrm{rec}}$ is injective on $m$-bit keys; hence
$b\mapsto\mathcal L$ and $b\mapsto\mathcal R$ are injective on their
keys, with $2^m$ values each.
\end{corollary}
\begin{proof}
The last bit is read from $\mathrm{free}$: after round $m$ the free
port is $0$ if the bit is $1$ and $2m$ if it is $0$. Deleting the two
outer ports and the pair added in the last round, and subtracting $1$
from every remaining port, recovers the matching after $m-1$ rounds;
induction recovers the whole key. Every $m$-bit key occurs: since $m\le A-1\le N-m$, the remaining $N-m$ bits can be given weight $A-1$ ($0\le A-1-j\le N-m$ for a key of weight $j$, since $j\le m\le A-1$).
Mirror and reversal are bijections, so the same holds for
$\mathcal R$ through $\mathrm{key}_R$.
\end{proof}

For the $B$ letter we use Corollary~\ref{bletter:pair}:
$\mathcal L_B=\mathcal L_{\mathrm{rec}}(0^m)$,
$\mathcal R_B=\mathrm{mirror}(\mathcal L_B)$,
$\mathrm{TH}_B=(w-1,0)$, and the $B$ graph is acyclic. Together with
Proposition~\ref{pair:right} this shows every $S$ letter graph and the
$B$ letter graph are acyclic with exactly one through path, of known
endpoints.

\section{Gluing and chains}\label{glueA:sec}

Glue letters along a cyclic word. Fix $0<r<d$, $N_0=d-r$ (the symbol
$N_0$ is used here only for the segment threshold), a word
$W:[0,d)\to\{\text{$S$ letters}\}\cup\{B\}$ with $W_x=B$ exactly for
$x\ge N_0$, and junctions indexed by positions $x\in[0,d)$ in the orbit
order $x\mapsto(x+r)\bmod d$. Junction $j$ is identified with the
$w$-set of ports $0,\dots,w-1$; the letter at the left of junction $j$
contributes its right pairing $\mathcal R_j$ and the letter at the
right contributes its left pairing $\mathcal L_{j+1}$ (indices modulo
$d$). Let $f_j^R=\mathrm{free}(\mathcal R_j)$ and
$f_j^L=\mathrm{free}(\mathcal L_{j+1})$, points of junction $j$, and let
$U_j$ be the \emph{multigraph union} of $\mathcal R_j$ and
$\mathcal L_{j+1}$ (a repeated edge is a $2$-cycle), not the set union. The glued
graph is obtained by joining the $U_j$ with the through edges
$\mathrm{TH}_j$ at $f_j^R$ and $\mathrm{TH}_{j+1}$ at $f_j^L$.

\begin{lemma}[Odd points]\label{glueA:odd}
In $U_j$, distinct free ports $f_j^R$ and $f_j^L$ each have degree $1$. If they coincide, their common vertex has degree $0$. Every other vertex has degree $2$. Hence the components of $U_j$ are one
$f_j^R$--$f_j^L$ path (a single isolated point if the free ports coincide)
plus disjoint cycles.
\end{lemma}
\begin{proof}
$\mathcal R_j$ and $\mathcal L_{j+1}$ are near-perfect matchings on
$w$ points, missing exactly $f_j^R$ and $f_j^L$ respectively.
\end{proof}

\begin{theorem}[Connectivity criterion]\label{glueA:comp}
The glued graph is a single cycle if and only if every $U_j$ is
connected, in which case $U_j$ is the Hamiltonian $f_j^R$--$f_j^L$
path covering junction $j$. This holds for every word length $M\ge1$,
independently of $A$; the case $M=1$ is included.
\end{theorem}
\begin{proof}
Edges of $\mathcal R_j$ and $\mathcal L_{j+1}$ stay inside junction
$j$; the only edges leaving $j$ are $\mathrm{TH}_j$ at $f_j^R$ and
$\mathrm{TH}_{j+1}$ at $f_j^L$. Any cycle component $C$ of $U_j$ therefore has no edge to the outside in the glued graph: $C$ contains neither free point (those lie on the path component), so no through edge is attached to either endpoint, and inside the glued graph $C$ is a whole component by itself.

Forward: if every $U_j$ is connected, Lemma~\ref{glueA:odd} makes it
the $f_j^R$--$f_j^L$ Hamiltonian path. Walk the glued graph from
$f_0^R$ along $U_0$ to $f_0^L$, across $\mathrm{TH}_1$ to $f_1^R$, along
$U_1$ to $f_1^L$, and so on for $M$ steps back to the start. The
junction vertex sets are disjoint, each segment is a simple path, and
the through edges are distinct, so no vertex repeats before returning;
the walk visits every vertex exactly once and is a single cycle.

Backward: if some $U_j$ is disconnected, Lemma~\ref{glueA:odd} gives a cycle component $C$ (the path component is unique). Since $w\ge3$, disconnectedness forces at least one cycle component disjoint from the path component. By the first paragraph $C$ is a component of the glued graph, while the path component still has vertices in junction $j$; the glued graph has at least two components and is not a single cycle.

$M=1$: there is one junction, $\mathrm{TH}_0$ joins $f_0^L$ to
$f_0^R$, and the glued graph is $U_0$ plus this closing edge. The same
argument gives a single cycle if and only if $U_0$ is connected. If
$f_0^R=f_0^L$ then that point is isolated in $U_0$ apart from the closing
edge joining it to itself, so $U_0$ is disconnected ($w\ge3$) and the glued
graph is not a single cycle; no loop convention is needed.
\end{proof}

For letters $X,Y$ define $C(X,Y)=1$ if the multigraph union
$\mathcal R(X)\cup\mathcal L(Y)$ is connected on the $w$ ports, and
$C(X,Y)=0$ otherwise (parallel edges retained). If the two free ports
coincide they are isolated in the union, so $C(X,Y)=0$; otherwise
exactly two points have degree $1$ and connectedness is equivalent to
one alternating Hamiltonian path. By Theorem~\ref{glueA:comp}, a word
glues to a single cycle if and only if $C$ equals $1$ at every junction.
Define, for $h\ge1$,
$g_A(h)=\sum_{X_1,\dots,X_h}C(B,X_1)C(X_1,X_2)\cdots C(X_h,B)$,
the sum over $S$-letters $X_i$, and $g_A(0)=C(B,B)$.

\begin{lemma}[$h=0$ convention]\label{glueA:cc}
$C(B,B)=1$, that is, $g_A(0)=1$.
\end{lemma}
\begin{proof}
By Corollary~\ref{bletter:pair},
$\mathrm{free}(\mathcal L_B)=w-1$ and $\mathrm{free}(\mathcal R_B)=0$,
distinct, so the union has exactly two odd points. The pairs of
$\mathcal L_B=\mathcal L_{\mathrm{rec}}(0^m)$ all have coordinate sum
$2m-1$: the pair added in round $i$ is $\{2i-1,0\}$ after the
subsequent $m-i$ shifts by $+1$ each, giving sum $2i-1+2(m-i)=2m-1$;
explicitly the pairs are $(2m-1-i,i)$, $0\le i<m$. By mirroring, the
pairs of $\mathcal R_B$ have sum $2m+1$. Alternating
$\mathcal L_B,\mathcal R_B,\mathcal L_B,\dots$ from port $0$ adds $2$
every two steps and visits the even ports in increasing order with the
odd ports in decreasing order between them, ending at $w-1$; hence the
union is one Hamiltonian path, connected, and $C(B,B)=1$.
\end{proof}

Write $d-r=qr+t$ with $0\le t<r$ and put $h_j=q+[j<t]$ for $0\le j<r$.

\begin{lemma}[Chain lengths]\label{glueA:chains}
For $0\le j<r$ and all $i\ge0$,
$j+ri<d-r\iff i<h_j$ and $j+ri<d\iff i\le h_j$. Every $x<d$ is uniquely
$x=j+ri$ with $j<r$ and $i\le h_j$.
\end{lemma}
\begin{proof}
$j+ri<d-r$ iff $i\le q-1$ ($j\ge t$) or $i\le q$ ($j<t$), i.e. $i<h_j$; adding $r$ gives $j+ri<d$ iff $i\le h_j$. Uniqueness is quotient and remainder modulo $r$.
\end{proof}

Chain $j$ consists of the $S$ positions $j,j+r,\dots,j+(h_j-1)r$
(possibly none, when $h_j=0$) followed by the $B$ position
$j+h_jr\in[d-r,d)$; the $r$ chains partition the $d$ positions, with
$d-r$ $S$ letters and $r$ $B$ letters in total. An $h$-chain is a list
$X_1,\dots,X_h$ of $S$ letters such that $BX_1\cdots X_hB$ is compatible
at all $h+1$ junctions (for $h=0$ this is the single junction of
Lemma~\ref{glueA:cc}).

\begin{lemma}[Splitting]\label{glueA:split}
Legal words are in bijection with families $(f_j)_{j<r}$ where $f_j$
is an $h_j$-chain: read the letters of chain $j$ at positions
$j,j+r,\dots$, and inversely place $B$ at every $x\ge d-r$ and the
$i$-th letter of $f_j$ at $j+ri<d-r$.
\end{lemma}
\begin{proof}
The shape condition ($B$ exactly at $x\ge d-r$) gives the inverse
placement; junction compatibility in the word is junction compatibility
inside each list, including the wrap junction from the $B$ at $d-r+j$
to position $j$, which is the closing junction of chain $j$. The maps
are inverse by the unique decomposition of Lemma~\ref{glueA:chains}
and by reading letters off their positions.
\end{proof}

\begin{lemma}[Chain weight]\label{glueA:weight}
The number of $h$-chains is $g_A(h)$, for every $h\ge0$.
\end{lemma}
\begin{proof}
For $h\ge1$, a tuple $(X_1,\dots,X_h)$ is an $h$-chain if and only if
every factor in the product
\[
 C(B,X_1)C(X_1,X_2)\cdots C(X_h,B)
\]
equals $1$.
The number of such tuples is the sum of the products over all tuples,
which is $g_A(h)$ (for $h\ge1$ this is also $uM^{h-1}v$ with $u_X=C(B,X)$, $M_{XY}=C(X,Y)$, $v_X=C(X,B)$; for $h=1$ this is $uM^{0}v$ with $M^0=I$). For $h=0$ there is one
empty chain, and $g_A(0)=C(B,B)=1$ by Lemma~\ref{glueA:cc}.
\end{proof}

\begin{theorem}[Product formula]\label{glueA:count}
For coprime $a<b$ with $d=b-a>2$, $A=\lfloor b/d\rfloor\ge2$,
$r=a\bmod d$ and $d-r=qr+t$ ($0\le t<r$), the number of tours of
$\Pi(a,b,n)$, $n=2Ab-d$, as edge sets is
$g_A(q+1)^t\,g_A(q)^{r-t}$.
\end{theorem}
\begin{proof}
Coprimality gives $\gcd(r,d)=1$ and $0<r<d$, and $b=Ad+r$,
$a=(A-1)d+r$, $2a>b$; no further hypothesis is needed (the cases
$r=1$, $q=0$, $t=0$ are allowed; $2r=d$ would force $d=2$). By the
segment decomposition of Sections~\ref{setup:cols} and~\ref{boxes:sec} together with
Theorem~\ref{glueA:comp}, tours are in bijection with legal words of
length $d$: the $d=2$ ghost configurations are excluded by $d>2$
(Section~\ref{setup:cols}), every letter is an $S$ letter $S(b)$ or the unique $B$
letter (Theorem~\ref{boxes:G}, Theorem~\ref{bletter:unique}), and
single-cycle gluing is exactly $C=1$ at every junction
(Theorem~\ref{glueA:comp}). By Lemma~\ref{glueA:split} legal words are
products of $h_j$-chains over $j<r$, and by Lemma~\ref{glueA:weight}
the $j$-th factor has $g_A(h_j)$ elements. Since $h_j=q+1$ for $j<t$
and $h_j=q$ for $t\le j<r$, the count is
$\prod_j g_A(h_j)=g_A(q+1)^t g_A(q)^{r-t}$; an empty chain class
($q=0$, $j\ge t$) contributes the factor $g_A(0)=1$, as it must for a
chain consisting of its single $B$. In particular if $2r>d$ then
$q=0$, $t=d-r$, and the count is $g_A(1)^{d-r}$.
\end{proof}

\section{Computational checks}\label{checksA:sec}

The checks in this section are not part of the proof; every assertion
above is proved for all $A$ without enumeration. They recompute
$g_A$ from the definitions of Sections~\ref{setup:intro} and~\ref{pair:sec} (the recursion for $\mathcal L$, mirroring for $\mathcal R$, connectedness for $C$) and
compare $g_A(q+1)^tg_A(q)^{r-t}$ against independently tabulated tour
counts. The enumeration covers $A=2,3,4,5$:
\begin{center}
\begin{tabular}{c|l|c|c|l}
$A$ & $g_A(0),g_A(1),g_A(2),g_A(3),g_A(4)$ & rows & $\max d$ &
comparison source\\ \hline
2 & $1,1,2,3,5$ & 3042 & 100 & all coprime $1\le r<d\le100$ with $d\ge3$\\
3 & $1,3,18,90,468$ & 20 & 8 & table in \cite{count345}\\
4 & $1,1,28,199,2017$ & 44 & 12 & independently tabulated $A=4$ data in \cite{count345} \\
5 & $1,5,325,9225,311225$ & 44 & 12 & independently tabulated $A=5$ data in \cite{count345}
\end{tabular}
\end{center}
All 3150 rows agree. The finite identities behind Sections~\ref{boxes:sec}
and~\ref{pair:sec} were also tested exhaustively and by sampling on small $A$ as
auxiliary sanity checks only, not as part of the proof: legal masks exhaustively
for $A=2,\ldots,7$ with family and sampled checks to $A=10$; meeting identities
for $A=2,\ldots,10$; left-pairing and staging identities for all letters for
$A=2,\ldots,10$ (staging recomputed per column for $A=2,\ldots,9$); and
right-pairing identities for all $125475$ letters for $A=2,\ldots,10$. These are
counterexample searches only; no finite range is asserted as proof. Inside Lean~4,
\texttt{Proofs/ConjAW\_Spec.lean} verifies the table values
$g_A(0),\ldots,g_A(4)$ for $A=2,3,4,5$ by \texttt{decide +kernel}
(\texttt{table2}--\texttt{table5}), independently of the proof of
\texttt{tour\_count\_general}.

\section{Lean~4 formalization}\label{formalA:sec}

The main theorem is formalized in Lean~4~\cite{lean} with narrow
Mathlib~\cite{mathlib} imports. The public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean} at \REPOSTATUS{}
contains the theorem \texttt{Leaper.tour\_count\_general} in
\texttt{Proofs/ConjAW\_Main.lean}, proved across 41 modules
\texttt{Proofs/ConjAW\_*.lean} (23\,426 lines; 42 files and 23\,435
lines including \texttt{Proofs/\allowbreak Check/\allowbreak ConjAW\_Main.lean}),
reusing \texttt{Leaper\_Defs}, \texttt{Leaper\_Bridge} and
\texttt{Conj3W\_Cycle}. The exact statement is:
\begin{Verbatim}[fontsize=\small]
theorem tour_count_general (a b : ℕ) (hcop : Nat.Coprime a b)
    (hA : 2 ≤ b / (b - a)) (hd : 2 < b - a) :
    {E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))) |
        IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E}.ncard
      = gA (b / (b - a)) ((b - a - a % (b - a)) / (a % (b - a)) + 1)
          ^ ((b - a - a % (b - a)) % (a % (b - a)))
        * gA (b / (b - a)) ((b - a - a % (b - a)) / (a % (b - a)))
          ^ (a % (b - a) - (b - a - a % (b - a)) % (a % (b - a))) := by
\end{Verbatim}
Here $A=b/(b-a)$ is the integer division $\lfloor b/d\rfloor$ for
$d=b-a$, $r=a\bmod d$ is written $a\%(b-a)$ in Lean, $q=(d-r)/r$ and
$t=(d-r)\bmod r$, so the exponents are $t$ and $r-t$, and $n=2Ab-d$;
this matches Theorem~\ref{setup:main}. The function $g_A$, written
\texttt{gA} in Lean, is defined in \texttt{Proofs/ConjAW\_Spec.lean}
by the pairing transfer (\texttt{advance} and \texttt{weights}),
matching the definition of $g_A$ in Section~\ref{setup:intro}.

The modules correspond to the sections of this note as follows.
\texttt{ConjAW\_Defs}, \texttt{ConjAW\_Spec} and
\texttt{ConjAW\_DefsG} give the general definitions, the frozen
specification with $g_A$, and the parameter substitution
(Section~\ref{setup:intro}). \texttt{ConjAW\_Cols},
\texttt{ConjAW\_Model}, \texttt{ConjAW\_Edges},
\texttt{ConjAW\_Graph} and \texttt{ConjAW\_Cycle} formalize the
columns, heights and first return, the letter model, edge orientation
and degrees, the graphs, and the cycle criterion
(Section~\ref{setup:cols}). \texttt{ConjAW\_Boxes},
\texttt{ConjAW\_BoxesHyp}, \texttt{ConjAW\_StepHyp},
\texttt{ConjAW\_GProof}, \texttt{ConjAW\_LocalBase} and
\texttt{ConjAW\_Local} give the box pinning, the forward, backward and
$K$-box hypotheses, the step hypotheses, the classification of
segment fillings, and the local masks (Section~\ref{boxes:sec}).
\texttt{ConjAW\_ReturnBase}, \texttt{ConjAW\_ReturnF},
\texttt{ConjAW\_ReturnT} and \texttt{ConjAW\_Return} give the return
table over the unshifted segments, short segments in
\texttt{ConjAW\_ReturnF} and long segments in \texttt{ConjAW\_ReturnT}
(Sections~\ref{setup:cols} and~\ref{boxes:sec}).
\texttt{ConjAW\_Flood}, \texttt{ConjAW\_Masks}, \texttt{ConjAW\_Codec},
\texttt{ConjAW\_Color} and \texttt{ConjAW\_Ghost} give the flood-fill
machinery on the specification, readings of an edge set along the
templates, encoding and decoding between $2$-factors and words,
patched colourings, and the exclusion of ghosts
(Sections~\ref{setup:cols},~\ref{boxes:sec} and~\ref{pair:sec}).
\texttt{ConjAW\_PairRule}, \texttt{ConjAW\_PairMirror},
\texttt{ConjAW\_PairLeft}, \texttt{ConjAW\_PairLeftWalk},
\texttt{ConjAW\_PairLeftCol}, \texttt{ConjAW\_Pairings},
\texttt{ConjAW\_RoutesBase} and \texttt{ConjAW\_Routes} give the
pairings engine: the closed-form letter masks and edge predicates,
the mirror isomorphisms, the left-half walk and flat-colouring
inductions, the assembled pairings, and the routes
(Section~\ref{pair:sec}). \texttt{ConjAW\_LemmaP},
\texttt{ConjAW\_BLetter}, \texttt{ConjAW\_CountWork} and
\texttt{ConjAW\_Count} give the prefix-count bounds, the long-segment
letter assembled from two short halves, and the counting of legal
words into chains (Sections~\ref{boxes:sec},~\ref{bletter:sec}
and~\ref{glueA:sec}). \texttt{ConjAW\_Extend}, \texttt{ConjAW\_Join},
\texttt{ConjAW\_Glue}, \texttt{ConjAW\_GlueExt},
\texttt{ConjAW\_Bijection} and \texttt{ConjAW\_Main} give port
extension to a segment, connectivity if and only if legality, the
gluing layer, the tour-to-word equivalence, and finally the bijection
between tours and legal words and the count
(Section~\ref{glueA:sec}).

The build was carried out serially, one module at a time in dependency
order, under a $5$~GB memory cap, with Lean~4 (v4.36.0) and Mathlib.
The check file \texttt{Proofs/Check/ConjAW\_Main.lean} (2865 jobs)
prints the axioms of \texttt{Leaper.tour\_count\_general} and six
\texttt{ConjAW} theorems (\texttt{tour\_words}, \texttt{gA\_zero},
\texttt{large\_r}, \texttt{joinW}, \texttt{extendW} and
\texttt{routeExistsW}); each depends only on the standard axioms
\texttt{[propext, Classical.choice, Quot.sound]}. There is no
\texttt{sorry}, no \texttt{admit}, no custom \texttt{axiom} and no
\texttt{native\_decide}.

Eight proof modules raise the heartbeat limit, with values between
800000 and 4000000: \texttt{ConjAW\_Spec}, \texttt{ConjAW\_StepHyp},
\texttt{ConjAW\_BoxesHyp}, \texttt{ConjAW\_ReturnF},
\texttt{ConjAW\_PairRule}, \texttt{ConjAW\_PairMirror},
\texttt{ConjAW\_PairLeftWalk} and \texttt{ConjAW\_PairLeftCol}. In
addition, \texttt{ConjAW\_Spec} sets \texttt{maxRecDepth 8000} and
uses \texttt{decide +kernel} for the four standalone sanity tables
\texttt{table2}--\texttt{table5}; \texttt{tour\_count\_general} does
not depend on these tables.

The earlier fixed-case formalizations \texttt{Leaper.tour\_count\_a3},
\texttt{Leaper.tour\_count\_a4} and \texttt{Leaper.tour\_count\_a5}
in~\cite{count345} are subsumed by the general formalization: the
sanity tables show that $g_A$ for $A=3,4,5$ reproduces the values
used there.

\section*{Acknowledgments}
This paper is primarily AI-generated (prepared with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu; no human author is claimed.

\end{document}